\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,graphicx,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{wine}{RGB}{124,36,45}
\definecolor{ink}{RGB}{21,66,116}
\definecolor{pine}{RGB}{18,98,72}
\usepackage[colorlinks,linkcolor=wine,citecolor=pine,urlcolor=ink,linktocpage,
 pagebackref,bookmarksopen,bookmarksopenlevel=1,bookmarksnumbered,
 pdftitle={Waldschmidt's rank conjecture and algebraic independence of p-adic abelian logarithms},
 pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage{thmtools,thm-restate}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[2]
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt}
\setlist[enumerate]{label=\textup{(\roman*)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rd}{\operatorname{rd}}
\newcommand{\size}{\operatorname{size}}
\newcommand{\Tor}{\mathrm{tors}}

\newcommand{\dR}{\mathrm{dR}}

\newcommand{\lat}{\mathcal L}
\newcommand{\st}{\mathcal D}
\newcommand{\us}{\mathcal U}
\newcommand{\precis}{\mathsf P}
\newcommand{\grid}{\mathcal G}
\newcommand{\target}{T_{\mathrm{id}}}

\newcommand{\zz}{\boldsymbol\ell}

\newcommand{\oaurl}{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2}

\title{Waldschmidt's Rank Conjecture and Algebraic\\
 Independence of $p$-adic Abelian Logarithms}
\author{Kun He\thanks{Renmin University of China. \texttt{hekun2023@ruc.edu.cn}}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \texttt{1120233310@bit.edu.cn}}}
\date{December 20, 2026}
\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
Let $A$ be an abelian variety over the rationals, simple over the rationals.
Waldschmidt conjectured that the dimension of the $p$-adic closure of any subgroup
of $A(\mathbb Q)$ is the smaller of its rank and the dimension of $A$.
We prove this formula for every prime, including $2$ and primes of bad reduction.
More generally, if an algebraic point on an abelian variety generates a
Zariski-dense cyclic subgroup, the logarithm of any algebraic lift to the
universal vector extension has algebraically independent coordinates in
an algebraic basis.
We adapt the division grids of Fan and Wan by translating torsion on
the original variety and interpolating the resulting Taylor polynomials.
Tate--Voloch separation controls the translations, while a homogeneous
equation in a full period frame gives a strict dimension drop.
The proof uses two recent results of OpenAI, the arithmetic tensor
obstruction and the connected Mumford--Tate theorem for abelian varieties.
\end{abstract}
\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\bigskip
\noindent{\large\bfseries Guide to the notation}\par\smallskip
\begingroup
\renewcommand{\arraystretch}{1.10}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Symbol & Meaning & Reference\\
\midrule
$B,E,\zz$ & Base, universal vector extension, lifted logarithm
 & \cref{sec:overview}\\
$n,d,b$ & $2\dim B$, $1+n+n^2$, $d^k$ & \cref{eq:V,eq:scales}\\
$G,D_k$ & Mumford--Tate group and orbit span dimension
 & \cref{eq:Dk}\\
$H,\us$ & Polynomial tensor and rational sample space & \cref{eq:exclude,eq:projection}\\
$D_\sigma,K_z$ & Comparison map and shear & \cref{eq:DK}\\
$Q,\grid_N(Q)$ & Small multiple and its marked division grid
 & \cref{sec:grids}\\
$K_N,v_0$ & Division field and chosen place of $F$ & \cref{lem:field}\\
$m,N$ & Index of $S$ and division level $m^k$ & \cref{eq:scales}\\
$D,d_W(S)$ & Threshold and index after adding $W_N$ & \cref{eq:index,eq:scales}\\
$R,U$ & Auxiliary scales with $U^{O(1)}=o(R)$ & \cref{eq:scales}\\
$\precis,q,t$ & Local precision, divisibility exponent, power & \cref{eq:scales}\\
$\nu,d_0$ & Number of bit sites and data dimension & \cref{eq:chain}\\
$J,J',L$ & Truncation orders and jets per group & \cref{sec:coupling}\\
$a,H_0,\st$ & Full selections, remaining dimension, state dimension
 & \cref{eq:state}\\
$M_*,M_{\sigma,j}$ & Marked and sample coordinate maps & \cref{sec:gridrole}, \eqref{eq:Mj}\\
$L_r,L_{r,v}$ & Marked shift and polynomial substitute & \cref{eq:true,eq:cancel}\\
\bottomrule
\end{tabular*}
\endgroup

\medskip
\noindent\textbf{Order of choices.}
Fix the conjugate cones before $k$, then keep $k$ fixed as $m$ grows.
Use arbitrary conditioned levels for the conjugation estimate.
Select a level before constructing the polynomial samples.
Fix those samples before choosing the accuracy of their complex models.
In the separate amplification argument of \cref{prop:finite}, the
level stays fixed while the final tensor power tends to infinity.

\clearpage
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}

A rational point of infinite order on an elliptic curve generates an open
subgroup after taking its closure in the $p$-adic topology. In dimension two
the analogous assertion for two independent points already asks for the
nonvanishing of a determinant. Linear independence over the algebraic numbers
of the entries, even when available, would leave this question open.
In general one must also account for the algebraic subgroups of the product
containing the tuple of points.

For an abelian variety $A/\Q$, write $\log_{A,p}$ for the Lie group logarithm
on $A(\Q_p)$, normalized to have differential the identity. For
$\Gamma\le A(\Q)$ let $\overline\Gamma_p$ denote its closure in $A(\Q_p)$.
The dimension below is the $p$-adic Lie dimension. The group $\Gamma$ is
finitely generated by Mordell--Weil \cite[Theorem 16.7]{AV}.

\begin{theorem}[Waldschmidt's Conjecture 1 {\cite{W}}]\label{th:rank}
Let $A$ be an abelian variety of dimension $g$ over $\Q$ with no nonzero
proper abelian subvariety defined over $\Q$. For every subgroup
$\Gamma\le A(\Q)$ of rank $r$ and every prime $p$,
\[
 \dim\overline\Gamma_p
 =\rk_{\Z_p}\langle\log_{A,p}\Gamma\rangle_{\Z_p}
 =\dim_{\Q_p}\Span_{\Q_p}\log_{A,p}\Gamma
 =\min(g,r).
\]
\end{theorem}

The first two equalities are local facts. For $g>0$, Waldschmidt proved the lower
bound $rg/(r+2g)$ for the common dimension, hence equality with $g$
for $r>2g(g-1)$ \cite[Theorem 2 and Corollary 3]{W}.
The last equality in \cref{th:rank} holds also in the middle range, in
particular when $r=g$. We impose no condition on the reduction of $A$ at
$p$, and simplicity is over $\Q$ throughout the rank statement.

\subsection{A stronger result on logarithms}

Fix an embedding $\Qb\hookrightarrow\C_p$, the completion of an algebraic
closure of $\Q_p$. An \emph{algebraic basis} of a Lie algebra means a
basis over $\Qb$. The logarithm of an algebraic point is evaluated over a
finite extension of $\Q_p$, by multiplying into an exponential neighborhood,
taking the inverse exponential and dividing back. We justify this convention
also for vector extensions in \cref{sec:rank}.

\begin{theorem}[Abelian logarithms]\label{th:ab}
Let $B/\Qb$ be an abelian variety and let $P\in B(\Qb)$ generate a
Zariski-dense cyclic subgroup. For every prime $p$ and every embedding
$\Qb\hookrightarrow\C_p$, the coordinates of $\log_{B,p}P$ in any
algebraic basis of $\Lie B$ are algebraically independent over $\Qb$.
\end{theorem}

In particular, $B$ may be a proper abelian subvariety of a power of
another variety. This flexibility will allow us to replace many points by
one point without assuming that the tuple generates the whole product.
We prove the following stronger assertion. Write
\[
 0\longrightarrow W_B\longrightarrow B^\natural
   \xrightarrow{\pi} B\longrightarrow 0
\]
for the universal vector extension. Its kernel is the vector group of
$H^1(B,\mathcal O_B)^\vee$. Pushing out by linear forms on the kernel
identifies its dual with the space of extensions of $B$ by $\G_a$. For the complex uniformization see
\cite[\S1.1]{Gao} and \cite[\S3.3]{BC}.

\begin{restatable}[Logarithms on the universal vector extension]{theorem}{liftthm}
\label{th:lift}
Let $B/\Qb$ be an abelian variety of positive dimension, and let $\widetilde P\in B^\natural(\Qb)$
be any point such that $\Z\pi(\widetilde P)$ is Zariski dense in $B$.
For every prime $p$ and every embedding $\Qb\hookrightarrow\C_p$, the
$2\dim B$ coordinates of $\log_{B^\natural,p}\widetilde P$ in any
algebraic basis are algebraically independent over $\Qb$.
\end{restatable}

Changing the lift translates the logarithm by an algebraic vector.
Changing the basis acts by an invertible algebraic matrix. Independence
is asserted for each such choice separately. The theorem includes
supersingular reduction, bad reduction and $p=2$.

\paragraph{Dependence on recent results.}
Two inputs are taken from OpenAI's December 2026 work, at the common
revision \href{\oaurl}{\texttt{25d68c071b4859f800ddbe07a3d51f37830104d2}}.
We use the connected Mumford--Tate equality for abelian varieties
\cite[Theorem 1.1]{MT} together with Cadoret and Moonen
\cite[Theorem A(i)]{CM}, and the obstruction for products of two-site
and three-site equality tensors \cite{Rob}.
We give the precise versions in \cref{sec:grids,sec:obs}.
Our conclusions use these results as external theorems. In particular,
the formal statement we use for the tensor obstruction covers only one
part of the argument here. Readers wishing to separate out the recent
inputs may read all three theorems as implications from those two statements.

\subsection{Related work and the role of the division grids}

\paragraph{Closures and matrix spaces.}
Poonen \cite[Question 3.3]{Po} asked about the dimension of the closure for
finitely generated subgroups of commutative algebraic groups over $\Q$ subject to a compactness condition.
His upper bound minimizes $\dim H+r-\rk(\Gamma\cap H)$ over algebraic
subgroups $H$ defined over $\Q$. For a $\Q$-simple abelian variety only the
finite subgroups and the whole variety enter this minimum.
For $r\le g$ the prediction is also the rank assertion of
Prasad \cite[Conjecture 2]{Prasad}.
The preprint \cite[Theorem 1.1]{Ganz} studies the intermediate bound given by
generic matrix rank on the Lie algebra of a cyclic closure and the
computation of both bounds. Our use of a cyclic closure is closely related.
We show directly that every fixed rational projection of the appropriate
size gives a nonzero determinant on that space in the simple case.

The $p$-adic analytic subgroup theorem of Matev
\cite[Theorem 1]{Matev}, in the form of
Fuchs and Pham \cite[Theorem 2.2]{FP}, precludes an algebraic hyperplane through the origin
 containing the logarithm in \cref{th:ab} for $\dim B>0$.
In dimension one this follows from nonvanishing alone. In higher
dimension a non-torsion point has a nonzero logarithm and the resulting
algebraic subgroup would contain the point. Burungale, Skinner and Wan
\cite[Theorems 1.1 and 1.2, \S1.5]{BSW} obtain refined nonvanishing
for eigendifferentials under hypotheses on an endomorphism field and
discuss ranks of field spans under a structural rank conjecture.
For the corresponding formal substitution of variables for a basis of
complex or $p$-adic logarithms of algebraic numbers see Dasgupta
\cite[Conjectures 1.3 and 4.4]{Dasgupta}.
We need to exclude arbitrary polynomial relations on a potentially
smaller abelian variety. For comparison, our work on complex logarithms
\cite{HJ} studies dense cyclic generators on semiabelian varieties,
including a nonlinear relation on a nonsplit extension by a torus.
No complex logarithm independence or quantitative exponential geometry
result is used here.

\paragraph{Arithmetic tensors.}
The underlying method comes from OpenAI's arithmetic tensor geometry
\cite{ATG} and its application to logarithms of algebraic numbers
\cite[\S\S3--11]{LGK}. In particular, binary tests on character labels,
the obstruction to a matrix product with repeated blocks, and recovery
by a field trace come from that work. Fan and Wan \cite{FW} brought this
method to division points of abelian varieties in their study of Schneider's
cyclotomic height. We follow their construction closely. We use their
marked division grids, polar localization, simultaneous control of
heights, selection of auxiliary primes by conjugation, and the comparison
of the dimension of an orbit with that of a cone of frames.
The relevant arguments are in \cite[\S\S3--6, 15--19 and Appendix A]{FW}.
We give the estimates and deductions needed here from the stated
external inputs, including the steps adapted from those papers.

\paragraph{The change at the receiving prime.}
Fan and Wan work with good ordinary reduction at all places above $p$.
Their Proposition 18.1 includes independence statements for marked
logarithms over a field generated by a projection associated with the
unit-root splitting, under the assumptions of their Theorem B, including
connected Mumford--Tate equality. We do not use that proposition. The preprint
\cite[Proposed Theorem 1 and \S\S4--9]{St} proposes joint independence
including Bernardi heights for rational points on elliptic curves at good
primes $p\ge5$ and at good $p=3$ with $3\mid a_3$. Its argument also
uses a moving torsion section and polynomial correction.
We address logarithms alone. By omitting the height coordinate we can use
only the universal vector extension of the original abelian variety.
A single multiple of the point gives small translates of torsion in every
division field, and a fixed hyperplane controls all their affine charts.
We retain the whole frame, so that even after removing the height
coordinate a polynomial relation cuts down the dimension strictly.
These statements do not give the height pairings or independence over
the projection field considered in those works.

\paragraph{Organization.}
We prove the rank reduction next. In \cref{sec:overview} we formulate the
single tensor exclusion needed for the logarithm theorem and explain its
two uses of compression. The two dimensions it compares are computed in
\cref{sec:cone,sec:grids}. The arithmetic obstruction is developed in
\cref{sec:obs,sec:trace}, the character construction and the choice of
levels in \cref{sec:coupling,sec:readout,sec:blocks,sec:selection}.
The analytic and height estimates occupy
\cref{sec:charts,sec:approx,sec:heights,sec:transfer}.
We combine them in \cref{sec:synthesis}.

\section{A determinant on a cyclic closure}\label{sec:rank}

We first deduce the rank assertion, isolating the only use of simplicity.
It will matter that a matrix space meets every direction defined over
$\Q$. There is no need to make the same assertion over $\Qb$.

\paragraph{Logarithms.}
Over a finite extension $L$ of $\Q_p$, the exponential identifies a small
additive lattice in the Lie algebra of a commutative algebraic group with
an open subgroup \cite[pp.~12--13]{Lie}. For a vector extension $E\to B$ of an abelian variety,
the image of this subgroup is open by smoothness and hence has finite
index in the compact group $B(L)$. For any $X\in E(L)$ some multiple
$[a]X$ therefore differs from a point of the subgroup by a vector in the
kernel. Multiplication by a sufficiently large power of $p$ puts that
vector in the subgroup too. Dividing the local logarithm by the resulting
multiplier defines $\log_{E,p}X$. Taking common multiples in the intersection
of two such neighborhoods proves independence of choices, additivity
and compatibility with base change. Local functoriality of the exponential
then gives functoriality for algebraic homomorphisms. In particular the
kernel is precisely the torsion.

\begin{proof}[Proof of \cref{th:ab} from \cref{th:lift}]
In dimension zero the family is empty. Otherwise take an algebraic lift
$\widetilde P$ in the nonempty fiber over $P$. We have
$\log_{B,p}P=d\pi(\log_{B^\natural,p}\widetilde P)$.
The surjection $d\pi$ has an algebraic linear section, so pullback on
polynomials is injective. Now apply \cref{th:lift}.
\end{proof}

\begin{lemma}\label{lem:rank}
Suppose that $W\subseteq\Hom_\Q(\Q^s,V)$ is a linear space with
$Wu=V$ for all $0\ne u\in\Q^s$. For every surjection
$\rho:V\to\Q^s$, the restriction of $\det(\rho X)$ to $W$ is nonzero.
\end{lemma}
\begin{proof}
Choose $T\in\rho W$ of maximal rank $a$. If $a<s$, take
$0\ne u\in\ker T$, choose $x_i$ such that the $Tx_i$ form a basis of
$\im T$, and take $Y\in\rho W$ with $Yu\notin\im T$. The coefficient of
$t$ in
\[
 (T+tY)x_1\wedge\cdots\wedge(T+tY)x_a\wedge(T+tY)u
\]
is $Tx_1\wedge\cdots\wedge Tx_a\wedge Yu\ne0$.
Some rational $t$ thus increases the rank, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{th:rank} from \cref{th:ab}]
Take a small open subgroup $U$ of $A(\Q_p)$ on which the logarithm
is an analytic isomorphism onto a lattice. The closure of $\Gamma\cap U$
corresponds to the $\Z_p$-span of its logarithms, since a submodule of
a lattice is closed and integers are dense in $\Z_p$.
As $U$ has finite index, passing from $\Gamma\cap U$ to $\Gamma$
does not change the rank of that span. This proves the first two equalities.
The upper bound $s=\min(g,r)$ follows. For $s=0$ there is nothing to
prove, and for $s=1$ the logarithm of any non-torsion point is nonzero.

Choose $s\ge2$ points $P_i$ independent modulo torsion in $\Gamma$ and
put $R=(P_1,\ldots,P_s)$. Let $C$ be the identity component of the
geometric Zariski closure of $\Z R$ in $A^s$. The closure is an algebraic
subgroup by continuity of the group operations and density of the
product of the two cyclic sets in the product of their closures.
Both the closure and $C$ are Galois stable, hence defined over $\Q$.
If $a>0$ kills the component group, multiplication by $a$ maps the
closure onto $C$, since $[a]C=C$. Thus $\Z([a]R)$ is dense in $C$.

Set $V=\Lie A$ and regard $W=\Lie C\subseteq V^s$ as a matrix space.
For $0\ne u\in\Z^s$, the homomorphism $C\to A$ given by summing the
coordinates with coefficients $u_i$ has in its image the non-torsion point
$[a]\sum_i [u_i]P_i$. Its image is an abelian subvariety defined over
$\Q$, so is all of $A$. Its differential is surjective in characteristic
zero. Clearing denominators gives $Wu=V$ for all nonzero rational $u$.

Choose any rational surjection $\rho:V\to\Q^s$.
By \cref{lem:rank,th:ab}, the degree-$s$ polynomial $\det(\rho X)$
is nonzero at $\log_{C,p}([a]R)$. Its columns before projection
are $a\log_{A,p}P_i$. These are therefore independent over $\Q_p$.
\end{proof}

\section{Proof overview and the tensor exclusion}\label{sec:overview}

Write $E=B^\natural$, $P=\pi(\widetilde P)$, $n=2\dim B$, $\zz=\log_{E,p}\widetilde P$, and
$\tau=2\pi i$. Fix a number field $F_0$ of definition for
$B,\widetilde P$ and a basis of $\Lie E$. Choose a distinguished complex
embedding, and for every complex embedding $\sigma$ of $F_0$ choose
an integral basis of first homology. Write $\Omega_\sigma$ for the matrix
whose columns are the corresponding periods of $E^\sigma$, in the
conjugate Lie basis. These square matrices are invertible
(\cref{lem:period}). An embedding of a larger field always uses the
basis for its restriction.

\subsection{A relation as a family of small spans}

To see the issue, suppose that $f(\zz)=0$ for a nonzero algebraic
polynomial. One wants to evaluate a polynomial family at many integral
$j$ to interpolate its value at $\zz$. Typically $f(j)\ne0$. Even if
one could impose one equation at every sample, its coefficients could
depend on a transcendental period matrix. The following construction
handles both problems.

Use the vector space and transformations
\begin{align}
 V&=\Q\oplus\Q^n\oplus\Mat_n(\Q),\qquad e=(1,0,I_n),\qquad d=\dim V,
 \label{eq:V}\\
 K_z(x,v,S)&=(x,v-zx,S),\qquad C_\sigma=\tau\Omega_\sigma^{-1},\notag\\
 D_\sigma(x,v,S)&=(\tau x,C_\sigma v,C_\sigma S).\label{eq:DK}
\end{align}
All matrix blocks are ordered by columns. The last $n$ columns record
a full frame. Under simultaneous left multiplication of the vector and
frame by $C_\sigma$, the expression $-S^{-1}v$ is unchanged. At $K_z e$
it equals $z$. Thus $f(-S^{-1}v)=0$, after homogenization, can be used
at all embeddings. We will project tensor powers onto the span cut out
by this equation and undo the shear $K_z$. Projection fixes the desired
value at $\zz$ and forces the transformed samples into the same small space.

The relevant dimension comes from the Mumford--Tate group $G$ of
$H_1(B(\C),\Q)$ at the distinguished embedding, including weight scalars.
For $k\ge2$ put
\begin{equation}\label{eq:Dk}
 b_j=\dim_\C\Span\{g^{\otimes j}:g\in G(\C)\},\quad b_0=1,\qquad
 D_k=\sum_{j=0}^k\binom{n+k-j}{n}b_j .
\end{equation}
Here $g$ is viewed as a vector of $n^2$ entries.
The value $D_k$ counts restrictions of homogeneous forms of degree $k$
to the cone with free first and second blocks and matrix block in
$\overline G$. A proper hypersurface section costs one power of $k$
in this count. The same $D_k$ is a lower bound forced by Galois action
on division points, through a less direct argument.

For example, if $n=2$ and $G=\GL_2$, the matrix cone is the space
of all two-by-two matrices. The full cone has seven free coordinates,
so $D_k=\binom{k+6}{6}$. A nonzero homogeneous equation of fixed
degree $a$ on this cone leaves at most
$\binom{k+6}{6}-\binom{k-a+6}{6}=O_a(k^5)$ independent restrictions
for $k\ge a$, by multiplying the equation by all forms of degree $k-a$.
The proof uses the same gap on an arbitrary Mumford--Tate cone.

\begin{restatable}[Exclusion on a marked division grid]{theorem}{exclusion}
\label{th:excl}
Under the hypotheses of \cref{th:lift}, fix the data of \cref{sec:overview} and $k\ge2$.
Suppose $F/F_0$ is a finite extension inside $\Qb$,
$H(z)\in V^{\otimes k}\otimes_\Q F[z_1,\ldots,z_n]$ and
$\us\subseteq V^{\otimes k}$ is a nonzero rational subspace. If
\begin{equation}\label{eq:exclude}
 H(\zz)=e^{\otimes k},\qquad
 (D_\sigma K_j)^{\otimes k}(\sigma H)(j)\in\us_\C
 \quad(\sigma:F\hookrightarrow\C,\ j\in\Z^n),
\end{equation}
then $\dim\us\ge D_k$. The first equality is evaluated using the fixed
$p$-adic embedding. The action $\sigma H$ is on coefficients.
\end{restatable}

\begin{proposition}[Dimension drop]\label{prop:drop}
If $\zz$ satisfies a nonzero polynomial over $\Qb$, then for one finite
$F/F_0$ and every sufficiently large $k$ there exist $H,\us$ satisfying
\eqref{eq:exclude} with $\deg H\le 2k$ and $0<\dim\us<D_k$.
\end{proposition}

\begin{proof}[Proof of \cref{th:lift} assuming \cref{prop:drop,th:excl}]
Fix the embedding and basis from the theorem. A relation over $\Qb$
would give the data of \cref{prop:drop}. Choose one such $k$ and apply
\cref{th:excl} with the same period bases. The two inequalities on
$\dim\us$ contradict each other.
\end{proof}

\subsection{The two roles of the grid}\label{sec:gridrole}

We describe the proof of \cref{th:excl}. The construction follows the
strategy of \cite[\S3]{FW}. Let $Q=[c]\widetilde P$ for a fixed positive
integer $c$ making $Q$ sufficiently small at the given place. At level
$N=m^k$ prime to $p$, the grid consists of an integer $i$ modulo $N$,
a solution of $[N]Y=[i]Q$, and $n$ independent slots for $N$-torsion
points. There is no independence condition on the points occupying those
slots. The grid is a finite group with $d$ coordinates modulo $N$.
In complex coordinates, for a logarithm $w$ of $Q$ and the distinguished
period matrix $\Omega$, the change of variables before exponentiation is
\[
 M_*(x,v,S)=(x,wx+\Omega v,\Omega S).
\]
Here $x=i/N$. At the chosen finite place the same $Y$ can be written as
$T+\exp_E(cx\zz)$ with $T$ torsion. Replacing $\zz$ by $z$ in the
Taylor expansion about $T$ gives the sample matrix
\[
 M_{\sigma,j}(x,v,S)=(x,cjx+\Omega_\sigma v,\Omega_\sigma S),\qquad
 \tau M_{\sigma,j}^{-1}=D_\sigma K_{cj}.
\]
The factor $c$ is harmless. The map $J_c(x,v,S)=(x,cv,S)$ fixes $e$,
commutes with $D_\sigma$ and satisfies $K_{cj}J_c=J_cK_j$.
We may replace $H,\us$ by $J_c^{\otimes k}H,J_c^{\otimes k}\us$.

\paragraph{Why two different calculations of the same shift are needed.}
A Fourier character of the grid, continued to a truncated neighborhood
of each row, gives an exact complex multiplication operator. Its entries
need not be algebraic. We approximate it in one complex embedding by
a matrix over the division field. Using the group law, we express the
same algebraic matrix at the places above $p$ by a polynomial in the
small displacement, with a controlled tail. At a complex embedding of an
integer sample this polynomial need no longer approximate the original
character. What survives is localization in frequency space. We need
only that short words in the multipliers have very few transitions
between well-separated frequency boxes, up to errors of small rank and
small norm. The boxes are chosen in the new labels.

\paragraph{A local difficulty.}
Bounding the height of each row separately and summing over all rows
would cost a power of $N$. We use one partition of most of the torsion grid
at all places. A fixed elimination identity ensures that only a bounded
number of rows per block can be very close to a pole at any given place.
A common right factor, differing from the identity by small relative
rank, controls these exceptional rows simultaneously. At the receiving place, Tate--Voloch
separation on $B$ bounds the proximity of torsion points off the divisor.
The addition law and invariant differentiation then give a common disc
of fixed radius on $E$. The only units required for
division in that disc are the auxiliary levels $N$.

\subsection{Reading digits and forcing repeated blocks}

The finite object is a product of matrices with a choice of two matrices
at each site. In one embedding it recovers the bits of a frequency.
Concretely, for $\nu$ bits and an auxiliary index $i$ the desired
array is
\[
 \target(z)_{(y',i'),(y,i)}={\bf1}_{y'=z=y}{\bf1}_{i'=i}.
\]
A typical bit test takes a short trigonometric approximation to a
half-circle and corrects the few frequencies in its transition region.
The phases are produced by mixed derivatives on $k$ groups of character
jets. To first order in this description, shifting one frequency in each
group and taking a mixed difference leaves just the product of the
increments. Taking increments of size at most $m$ implements a phase
at scale $N=m^k$. Lower-order derivative registers make the same
calculation work on entire boxes of frequencies.

One full derivative register has labels in a subgroup
$S\le\lat/N\lat$ of index $m$, where $\lat=V_\Z^{\otimes k}$ and
$V_\Z$ is the standard lattice in \eqref{eq:V}. An extra variable
truncated at order $m$ restores its dimension. The corresponding
Vandermonde nodes are evaluations on
$h=(\tau M_*^{-1}e)^{\otimes k}$. Conditioning this basis before
conjugation is essential for the bit tests. In other embeddings we need
a different property. For a rational space $W$ let $W_N$ be the image of
$W\cap\lat$ modulo $N$ and set
\begin{equation}\label{eq:index}
 d_W(S')=[\lat/N\lat:S'+W_N].
\end{equation}
When the transformed vector is very close to $W_\C$, a large value of
\eqref{eq:index} produces many identical blocks in every transition
matrix. For $W$ with a short integral basis we tile the restricted frequency
lattice within each coset of $S'\cap W_N$. The phase may depend on the
coset. Within it, short shifts act identically in the different boxes
up to errors at their boundaries and a final incomplete box. The resulting savings, repeated over many registers, are
too large for a tensor that recovers the bits.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=6pt,fill=ink!4},
 fin/.style={box,draw=pine,fill=pine!5}]
\node[box,text width=4.1cm] (a) at (0,0) {Conditioned basis at\\the chosen embedding};
\node[box,text width=4.1cm] (b) at (5.65,0) {Bit tests with\\small norm error};
\node[box,text width=4.1cm] (c) at (5.65,-1.65) {Few conjugates can have\\large index near $h$};
\node[box,text width=4.1cm] (d) at (0,-1.65) {Residual motion and\\selection of a level};
\node[fin,text width=4.1cm] (e) at (0,-3.3) {Large index for every\\space of dimension $<D_k$};
\node[fin,text width=4.1cm] (f) at (5.65,-3.3) {Repeated-block models\\for the grid samples};
\node[fin,text width=4.1cm] (g) at (5.65,-4.9) {Contradiction by recovery\\at the places above $p$};
\node[fin,text width=4.1cm] (i) at (0,-4.9) {Polynomial substitution\\and interpolation};
\draw[->] (a)--(b);
\draw[->] (b)--(c);
\draw[->] (c)--(d);
\draw[->] (d)--(e);
\draw[->] (e)--(f);
\draw[->] (f)--(g);
\draw[->] (i)--(g);
\end{tikzpicture}
\caption{Two applications of the trace obstruction. The upper rows
test the conjugates at a given level against one rational space close
to $h$ with a short integral basis. The lower rows use the finite
interpolation grid at the selected level and the rescaled space of
\eqref{eq:exclude}. No
conditioning estimate for the relabeled original columns enters either application.}
\label{fig:overview}
\end{figure}

\paragraph{First use of compression.}
The arithmetic tensor obstruction compares the price of sharing each
bit among three sites with the cost of a chain having repeated blocks.
A weighted field trace rules out compression at too many conjugate
embeddings. This supplies an arithmetic constraint on rational spaces
very near $h$. If such a space has dimension below $D_k$, its reductions
are moved by Galois elements at almost all primes. Averaging over these
elements and then over complements makes the index large too often,
contrary to the constraint. We obtain levels where the original basis is
conditioned and every space of dimension below $D_k$ has large index
after every linear relabeling. The first part uses a space near $h$.
The final index guarantee has no proximity condition.

\paragraph{Second use of compression.}
At each place above the chosen place, interpolate a tensor power of the
array on the common grid $\{0,\ldots,m^2\}^n$. Now the transformed vector lies
\emph{exactly} in the small space in \eqref{eq:exclude}, after the fixed
rescaling. At every complex embedding each grid sample thus admits
an approximation by a chain with repeated blocks and low-rank corrections. A second trace argument rules out this simultaneous
approximation. It permits arbitrary local interpolation coefficients.
This is why their denominators, especially at $2$, do not impose any
restriction on $p$.

\section{A hypersurface in the space of frames}\label{sec:cone}

We prove \cref{prop:drop}. The main descent issue in the argument of
\cref{sec:overview} concerns the matrix block. A linear image of an algebraic
cone under $C_\sigma$ need not be defined over $\Qb$. Following the frame
construction of Fan and Wan \cite[\S17.1, (17.5) and (18.1)]{FW}, we use endomorphisms of
tensor powers to describe the particular images we need.

\subsection{Periods and the rational stabilizer}

\begin{lemma}\label{lem:period}
For every $\sigma$, the period matrix $\Omega_\sigma$ is invertible and
is the matrix of the comparison from Betti homology to the complexification
of $H^1_{\dR}(B^\sigma)^\vee=\Lie E^\sigma$.
\end{lemma}
\begin{proof}
Work at one embedding. The exponential covers the connected commutative
complex Lie group $E(\C)$. The vector kernel is contractible, so the
period lattice maps isomorphically onto $H_1(B(\C),\Z)$.
If its columns fail to span the Lie algebra, a nonzero linear form killing
them gives a holomorphic homomorphism $E(\C)\to\C$. Its restriction
$\lambda$ to the vector kernel is complex linear and nonzero, since
otherwise the homomorphism factors through a compact group. The pushout
by $\lambda$ has a holomorphic retraction to its additive kernel.
Subtracting the retraction produces a holomorphic section over $B(\C)$.
This is algebraic by algebraization of holomorphic maps from a projective variety
\cite[Proposition 15]{Serre}. This contradicts the defining
isomorphism for the universal extension over $\C$.

For the direction of the comparison, pullback identifies
$H^1_{\dR}(B)$ with $H^1_{\dR}(E)$ by de Rham comparison
\cite[Theorem $1'$]{Groth} and the same
contractible fibers. Invariant one-forms on $E$ are closed. Integration
over a period loop evaluates the corresponding linear form on its period
column. Invertibility therefore makes their map to $H^1_{\dR}(E)$
injective, hence an isomorphism by dimension. Both identifications are
algebraic and commute with base change. Dualizing gives the stated
direction. See also \cite[\S3.3]{BC}.
\end{proof}

Write $L_E=\Lie E$ and $H_B=H_1(B(\C),\Q)$ at the distinguished embedding,
which we use to identify $\Qb$ with the algebraic numbers in $\C$.
The Mumford--Tate group $G$ is the smallest algebraic $\Q$-subgroup
through which the Hodge morphism factors over $\R$. It is connected
because the source is connected, and it contains the scalar subgroup
by the weight. Write $\overline G$ for its closure in $\Mat_n$.

\begin{lemma}\label{lem:cone}
There is an irreducible cone $Y\subseteq\Mat_n$ over $\Qb$, containing $I_n$
and linearly conjugate over $\C$ to $\overline G$, such that each
$C_\sigma\sigma(Y)$ is defined over $\Qb$. Here $\sigma$ may be extended
to the algebraic closure. After a fixed enlargement of $F_0$, these
images depend only on the restriction of $\sigma$ to that field.
\end{lemma}
\begin{proof}
We first give a finite description of $G$ by balanced tensors.
Take homogeneous generators over $\Q$ of the ideal of $\overline G$.
For each degree $a$ occurring, let $I_a$ be the forms of that degree
vanishing on $G$. Under right translation $f(X)\mapsto f(Xg)$ the
space of all such degree-$a$ forms before restriction is
$\operatorname{Sym}^a(H_B^{\oplus n})$, by considering the rows of $X$.
It is a polarizable pure Hodge structure and $I_a$ is a Hodge substructure.
A rational Hodge projection onto $I_a$ exists by orthogonal complementation.
It commutes with $G$ by minimality of the Mumford--Tate group.

Extend the projection by zero on the kernel of symmetrization in the
tensor power and take the blocks for the direct sum. This gives a finite
family $s_i\in\End(H_B^{\otimes a_i})$ of Hodge endomorphisms. An invertible
$g$ commuting on tensor powers with all these blocks preserves every
$I_a$ in question. For each generator $f$, evaluation of its translate
at $I_n$ gives $f(g)=0$. Thus the common stabilizer is exactly $G$,
including when the ideal is zero.

Choose an algebraic polarization. It identifies $H_B$ with
$H^1_B(B,\Q)(1)$, where the subscript on cohomology denotes Betti
realization. We get compatible Betti and algebraic de Rham identifications
of the endomorphism space with the K\"unneth summand
\[
 H^1_B(B,\Q)^{\otimes 2a}(a)\subseteq H^{2a}_B(B^{2a},\Q)(a).
\]
Deligne's absolute Hodge theorem for abelian varieties
\cite[Main Theorem 2.11]{Del} thus gives
$t_i\in\End_{\Qb}(L_E^{\otimes a_i})$ whose Betti realizations
\[
 s_{i,\sigma}=C_\sigma^{\otimes a_i}\sigma(t_i)
                   (C_\sigma^{\otimes a_i})^{-1}
\]
are rational at every embedding and equal $s_i$ at the distinguished
one. For descent we use the definition for arbitrary algebraically
closed fields following \cite[Proposition 2.9(a)]{Del}, choosing the
given model over $\Qb$. This avoids applying a finite-transcendence-degree
statement directly to $\C$. The formula follows from \cref{lem:period},
as the scalar $\tau$ cancels in conjugation.

Let $Y$ be the reduced closure of the invertible matrices commuting on
tensor powers with all $t_i$. At the distinguished embedding it is
$\Omega\overline G\Omega^{-1}$, an irreducible cone.
Under $S'=C_\sigma S$, the invertible locus of $\sigma(Y)$ becomes
the invertible solutions of
\[
 (S')^{\otimes a_i}\sigma(t_i)=s_{i,\sigma}(S')^{\otimes a_i}.
\]
These equations have algebraic coefficients. Taking the reduced closure
preserves this property. Fixing the coefficients of the tensors and
the equations of $Y$ over a number field proves the last assertion by
our convention on bases.
\end{proof}

\subsection{One projection for all samples}

For a reduced cone $Z$ in $V$ over a field of characteristic zero, let
$\mathcal L_k(Z)$ be the space in $V^{\otimes k}$ annihilated by the
linear forms $\lambda$ for which $\lambda(y^{\otimes k})$ vanishes on $Z$.
This construction commutes with field extension. Over an algebraic closure
it gives the span of the $y^{\otimes k}$, and its dimension equals the
degree-$k$ Hilbert function since these linear forms give all homogeneous
polynomials.

\begin{proof}[Proof of \cref{prop:drop}]
Put $X=\A^{1+n}\times Y$ and $\delta=1+n+\dim G$. This irreducible
cone has dimension $\delta$. The degree-$j$ Hilbert function of $Y$
is $b_j$ by \cref{lem:cone}. Counting the monomials in the other $1+n$
variables gives $\dim\mathcal L_k(X)=D_k\asymp k^{\delta-1}$ by the
Hilbert polynomial theorem \cite[Tag 00P6]{Stacks}.

Let $f$ be a nonzero relation of degree $s\ge1$ and put
\[
 f^h(t,z)=t^s f(z/t),\quad
 \Phi_f(v,S)=f^h(\det S,-\operatorname{adj}(S)v),\qquad
 Z_0=(X\cap\{\Phi_f=0\})_{\mathrm{red}} .
\]
The form has degree $ns$. At $S=I_n$ it is $f(-v)$, so
$\dim Z_0\le\delta-1$, even allowing components on the singular matrices.
The point $K_{\zz}e$ belongs to $Z_0$ over $\C_p$.
For any invertible $C$,
\[
 \Phi_{\sigma f}(Cv,CS)=(\det C)^s\Phi_{\sigma f}(v,S)
\]
by the adjugate identity, which holds also at singular $S$ by polynomial
continuation.

Fix $F$ containing $F_0$, the coefficients of $f$, and fields of definition
of the tensors and cones above. For each embedding $\sigma$ of $F$,
the transformed cone $D_\sigma\sigma(Z_0)$ is defined by a free $x$,
the matrix cone $C_\sigma\sigma(Y)$ and the equation $\Phi_{\sigma f}=0$,
with reduced structure. Hence it is algebraic over $\Qb$.
Take the union of these finitely many cones and all their algebraic
conjugates. Only finitely many cones occur in this union $Z_\Q$, since each
ideal has finitely many generators over a number field. It descends to $\Q$ by Galois stability
of the homogeneous ideal in each degree. All of this precedes the choice
of $k$. Consequently
\[
 \us=\mathcal L_k(Z_\Q),\qquad
 0<\dim\us=O(k^{\delta-2})<D_k
\]
for large $k$. Positivity follows, for instance, by taking a root of
$f(-v)$ over $\Qb$ and $x=1$, $S=I_n$.

Choose an $F$-linear projection $\Pi$ onto $\mathcal L_k(Z_0)$ and put
\begin{equation}\label{eq:projection}
 H(z)=K_{-z}^{\otimes k}\Pi\big((K_z e)^{\otimes k}\big).
\end{equation}
It has degree at most $2k$. At $\zz$ the projection acts as the identity.
At an integer $j$ the shears cancel and we obtain
\[
 (D_\sigma K_j)^{\otimes k}(\sigma H)(j)
 =D_\sigma^{\otimes k}(\sigma\Pi)((K_j e)^{\otimes k})
 \in\mathcal L_k(D_\sigma\sigma(Z_0))_\C\subseteq\us_\C .
\]
Thus the image of the projection, independently of whether $j$ is a
root, gives the second condition of \eqref{eq:exclude}.
\end{proof}

\section{Division grids and the dimension forced by Galois action}\label{sec:grids}

We now recover $D_k$ from the orbit of a single tensor. The link to
finite levels is that polynomial equations of fixed degree can be
tested on residual Galois images. We give the argument for the grid
with no toric coordinate, adapting \cite[\S\S5--6, 15--16]{FW}.

\subsection{Labels and fields}

Enlarge $F$ by a fixed finite extension when necessary.
For $Q=[c]\widetilde P\in E(F)$, $c>0$, and $N\ge2$, write
\[
 \grid_N(Q)=\{(i,Y,T_1,\ldots,T_n):0\le i<N,\ i\in\Z,\
    [N]Y=[i]Q,\ T_j\in E[N]\}.
\]
Also use $\grid_N(0)$. The group law adds the entries and subtracts
$(N,Q,0,\ldots,0)$ for a carry. Equivalently, allow integral first
coordinates and take the quotient by this element. Projection identifies
torsion and division fibers with those on $B$, since a lift of a solution
can be corrected uniquely in the vector kernel by division by $N$.
Choosing $[N]D=Q$ and a basis of $E[N]$, write $Y=[i]D+T$ and use
$(i,T,(T_j)_j)$ as coordinates in $V_\Z/NV_\Z$.
The Galois action in these coordinates has the form
\begin{equation}\label{eq:aff}
 A(u,g)(x,v,S)=(x,gv+xu,gS),\qquad u=\gamma D-D ,
\end{equation}
where $g$ is the torsion action. Reduction to $s\mid N$ is equivariant
and onto. For $i=i'+as$ with $0\le i'<s$ the map is
\[
 (i,Y,T_j)\longmapsto(i',[N/s]Y-[a]Q,[N/s]T_j),
\]
which is coordinate reduction in the induced bases. In particular the
action of the whole Galois group at level $s$ is obtained this way.

With $\Omega,w$ as in \cref{sec:overview}, take $D=\exp_E(w/N)$ and
use the periods divided by $N$ for the torsion basis. All these points
are algebraic because the fibers are finite. In these labels the last
$n+1$ columns are obtained by exponentiating the last columns of
$M_*(i,v,S)/N$. For the pure grid use $w=0$, separately at each embedding.
If $v_0\mid p$ is the chosen place and $Q=\exp_E(c\zz)$ in a small
additive exponential disc, then for $p\nmid N$ we have the isomorphism
\begin{equation}\label{eq:gridmap}
 \grid_N(0)\longrightarrow\grid_N(Q),\qquad
 (i,T,T_j)\longmapsto(i,T+\exp_E(ic\zz/N),T_j)
\end{equation}
at every place over $v_0$. Indeed $\exp_E(c\zz/N)$ is one of the
algebraic division points in the completion and its $N$-fold multiple
cancels the carry. Transporting the inverse to any complex embedding
gives one linear relabeling modulo $N$ for the entire grid, independent
of the functions later evaluated on it.

\begin{lemma}\label{lem:field}
The Galois field $K_N=F(E[N],[N]^{-1}Q,\mu_N)$ over $F$ contains
both grids. Its absolute degree and root discriminant
$\rd(K_N)=|\operatorname{disc} K_N|^{1/[K_N:\Q]}$ are $N^{O(1)}$.
With local weights $w_v=[K_{N,v}:\Q_p]/[K_N:\Q]$ for $v\mid p$,
\[
 \sum_{v\mid v_0}w_v=[F_{v_0}:\Q_p]/[F:\Q].
\]
\end{lemma}
\begin{proof}
The finite sets in the definition are Galois stable. Counting the two
entries of \eqref{eq:aff} and a cyclotomic unit gives
$u=[K_N:F]\le N^{n^2+n+1}$. By projection to $B$, away from a fixed
set $\Sigma$ of rational primes and the primes dividing $N$, these
fibers and roots of unity extend to finite \'etale schemes. Thus
ramification is supported there. For a place $w$ of $F$ and a place
above it of ramification index $e$, remove the unramified subextension.
The different exponent is at most $e-1+e\,\operatorname{ord}_w(e)$, with $\operatorname{ord}_w$ giving a uniformizer of $F_w$ value one.
Indeed the different is generated by the derivative of the Eisenstein
polynomial of a uniformizer \cite[Proposition 12.24]{Local}. The nonzero terms at the uniformizer have
distinct valuations modulo $e$, and the leading term gives this bound.
Since $e\mid u$, summing with residue degrees bounds the relative
discriminant exponent by $u(1+\operatorname{ord}_w u)$. The tower
formula \cite[Proposition 12.28]{Local} gives
$\rd(K_N)\le\rd(F)u\prod_{q\in\Sigma\ \mathrm{or}\ q\mid N}q$.
The weight identity follows by summing local degrees.
\end{proof}

\subsection{Testing polynomials on the residual image}

Let $H_\Z=H_1(B(\C),\Z)$, $H_\ell=H_\Z/\ell H_\Z=B[\ell]$, and let
$\mathscr G$ be the schematic closure of $G$ in $\GL(H_\Z)$.
The following is the monodromy input used here.
OpenAI \cite[Theorem 1.1]{MT} states that for every abelian variety over
a number field in $\C$ and every prime $\ell$, the identity component
of the Zariski closure of the Galois action on $H_\Z\otimes\Q_\ell$
is $G_{\Q_\ell}$ under comparison. By Cadoret--Moonen
\cite[Theorem A(i) and its preceding conventions]{CM}, after one fixed
finite extension the images are contained in $\mathscr G(\Z_\ell)$
with index bounded independently of $\ell$. The passage from cohomology
to homology is by inverse transpose on the dual lattice. Integral points
of the closure are exactly the lattice stabilizer in $G(\Q_\ell)$.
Any further fixed extension multiplies the index bound by at most its
degree. We only use these individual indices.

\begin{proposition}\label{prop:test}
After this extension and adjoining fields of definition of all geometric
endomorphisms of $B$, fix any further number field $F$, the multiplier $c$
and a degree $r$. For all sufficiently large primes $\ell$, the image on
$\grid_\ell(Q)$ consists of all $A(u,g)$ with $u\in H_\ell$ and
$g\in\Gamma_\ell$, the image on $B[\ell]$. A polynomial in $(u,g)$ over
$\overline{\F}_\ell$ of degree at most $r$ vanishing on these pairs
vanishes on $\A^n\times\mathscr G$ over $\overline{\F}_\ell$.
\end{proposition}
\begin{proof}
We separate the torsion action from the translation cocycle.

\paragraph{The pure image.}
Away from finitely many primes the fibers of $\mathscr G$ are smooth
and geometrically integral of dimension $q_G=\dim G$, by spreading out.
Smooth lifting and the index bound give
$[\mathscr G(\F_\ell):\Gamma_\ell]\le C_F$. In particular $\Gamma_\ell$
contains a scalar $aI\ne I$ for large $\ell$, by intersecting with the
scalar subgroup. The uniform Lang--Weil estimates
\cite[Theorem 7.7.1(i)--(ii)]{Poonen} give
$|\Gamma_\ell|\gg_F\ell^{q_G}$. A proper intersection with a hypersurface
of degree at most $r$ over $\F_\ell$ has $O_r(\ell^{q_G-1})$ points.
Indeed the coefficients parameterize one finite type family, adjoining
$\det^{-1}$ as a coordinate. For coefficients in a finite extension,
expand in a basis over $\F_\ell$. This proves detection on the pure group.

\paragraph{Endomorphisms modulo $\ell$.}
Put $\mathcal O=\End_{\Qb} B$, a finite free group by its faithful
integral homology realization. It suffices to define a basis over the
fixed extension. Let $\mathcal A$ be the rational linear span of $G$
in $\End(H_B)$, defined by its linear equations. Over $\Qb$ it is the
span of the geometric points and hence a unital algebra. Its action is
completely reducible, since rational invariant subspaces are Hodge
substructures and admit polarizable complements stable under $G$.
The faithful semisimple module makes $\mathcal A$ semisimple. We have
\[
 \End_{\mathcal A} H_B=\End_{\rm Hdg} H_B=\mathcal O\otimes\Q .
\]
In fact a Hodge endomorphism after clearing denominators preserves the
lattice and the complex structure, hence gives a holomorphic and therefore
algebraic endomorphism of $B_\C$. It descends by full faithfulness
\cite[p.~7, Extension of the base field]{Milne}.

Let $\mathcal A_\Z=\mathcal A\cap\End(H_\Z)$. The span of $\Gamma_\ell$
equals $\mathcal A_\Z\otimes\F_\ell$ for large $\ell$. Inclusion follows
from integral linear equations. For equality, choose independent algebraic
group elements spanning $\mathcal A_{\Qb}$. They remain independent after
reduction outside finitely many primes, and linear detection puts them
in the geometric span of $\Gamma_\ell$. The trace form
$(X,Y)\mapsto\Tr(L_{XY})$ of the left regular representation is
nondegenerate in characteristic zero, as one sees on matrix blocks.
Its determinant remains nonzero for large $\ell$. A radical element
would pair to zero with everything by nilpotence of the radical, so the
reduced algebra is semisimple. The equations for its commutant have
constant rank outside finitely many primes, and a basis of $\mathcal O$
remains independent there. It follows that
\[
 H_\ell\ \text{is semisimple as a $\Gamma_\ell$-module},\qquad
 \End_{\Gamma_\ell} H_\ell=\mathcal O/\ell\mathcal O .
\]

\paragraph{The translations.}
Take $[\ell]D_0=[c]P$ on $B$. The cocycle
$b(\gamma)=\gamma D_0-D_0$ on the absolute Galois group restricts
to a homomorphism on the kernel of the pure action, with stable image
$T\subseteq H_\ell$. If $T$ is proper, lift the projection onto a nonzero
invariant complement along $T$ to $\phi\in\mathcal O$.
Then $\phi b$ factors through a cocycle $b'$ on $\Gamma_\ell$. Since
$aI$ is central,
\[
 (a-1)b'(g)=(g-I)b'(aI).
\]
Thus $b'(g)=(g-I)t$ and $\phi D_0-t\in B(F)$. This implies
$[c]\phi P\in[\ell]B(F)$. But $\psi\mapsto[c]\psi P$ embeds $\mathcal O$
into $B(F)/B(F)_{\Tor}$ by density. Its image has finite index in its
saturation by Mordell--Weil, so reduction stays injective for large $\ell$.
This contradicts $\phi\bmod\ell\ne0$. Full translation follows. For
$\ell>r$ interpolate in $u$ on $H_\ell$ and then use pure detection on
each coefficient.
\end{proof}

\subsection{Movement of a nearby rational subspace}

For a nonzero rational space $W\subseteq\lat_\Q$ let $B(W)\ge1$ be the least sup-norm bound for
a basis of $W\cap\lat$, and $W_s$ its image modulo $s$.
Let $g_{\gamma,N}$ denote the full action \eqref{eq:aff} in grid labels.

\begin{proposition}\label{prop:move}
Fix $k\ge2$ and $h=(x_*,v_*,S_*)^{\otimes k}$ with $x_*\ne0$ and
$S_*$ invertible. There is $\eta>0$ such that if
$\dim W<D_k$ and $\dist(h,W_\C)<\eta$, then outside a set of
$O(1+\log B(W))$ primes $\ell$, for every $N$ divisible by $\ell$ some
$\gamma\in\Gal(K_N/F)$ moves $W_\ell$ by $g_{\gamma,N}^{\otimes k}$
modulo $\ell$.
\end{proposition}
\begin{proof}
The orbit of $(x_*,v_*,S_*)$ under the complex group \eqref{eq:aff} is
$\{x_*\}\times\A^n\times GS_*$. Its cone has closure
$\A^{1+n}\times\overline G S_*$ because $G$ contains the scalars.
Right multiplication by $S_*$ is a linear isomorphism. By the Hilbert
function calculation of \cref{sec:cone}, the orbit of $h$ spans dimension
$D_k$, with $2\le D_k\le d^k$.

Choose $D_k$ operators $A_i=A(u_i,g_i)^{\otimes k}$ with algebraic
parameters such that the $A_i h$ are independent. Algebraic points are
Zariski dense even for complex equations, by expanding the finitely many
coefficients over $\Qb$. One nonzero minor remains nonzero for every
vector within some $\eta$ of $h$. If $w_j$ is a saturated basis for $W$
as above, the columns $A_i w_j$ therefore have rank at least $D_k$.
Clear fixed denominators and take one nonzero minor of that order in
a fixed number field. Each conjugate has modulus $\ll B(W)^{D_k}$.
Its nonzero integral norm excludes only $O(1+\log B(W))$ primes.
Outside these and fixed exceptions, the columns retain rank at least
$D_k$ after reduction.

If $W_\ell$ were stable, equivariant reduction of the grid gives stability
under the entire residual image. For $\lambda$ annihilating $W_\ell$,
the equations $\lambda(A(u,g)^{\otimes k}\bar w_j)=0$ have degree
at most $k$. By \cref{prop:test} they hold on the geometric group. The
reduced columns would all lie in $W_\ell\otimes\overline{\F}_\ell$,
of dimension $\dim W<D_k$ by saturation. This contradicts the minor.
The excluded primes are independent of $N$.
\end{proof}

\section{The cost of a binary test}\label{sec:obs}

We derive a finite-scale consequence of the arithmetic tensor obstruction,
following \cite[\S\S4--5]{LGK} and \cite[\S3 and Appendix A]{FW}.
It is important here that the theorem about each fixed tensor gives a
conclusion for a varying family of matrix products.

\subsection{Parameters and compressed chains}\label{sec:scales}

All logarithms of positive real sizes, including those in the prime counts, are binary. The integers $d,k\ge2$ are fixed.
Throughout, $m$ tends to infinity through positive integers. We distinguish the
precision $\precis$ from the point $P$ and the scale $D$ from $D_k$.
\begin{equation}\label{eq:scales}
\begin{gathered}
 b=d^k,\quad N=m^k,\quad X=\log m,\quad L=\lceil X^3\rceil,\quad
 U=\lceil X^{10k}\rceil,\quad R=2^{(\log X)^2},\quad \alpha=(100bk)^{-1},\\
 D>1,\quad \log R=o(\log D),\qquad \log D=o(\log m),\\
 \precis=mD^{2\alpha},\qquad q=\lceil mD^{\alpha/2}\rceil,\qquad t=U^{100}.
\end{gathered}
\end{equation}
Thus $U^{O(1)}=o(R)$, $R^{O(1)}=o(D^\epsilon)$ for every fixed $\epsilon>0$,
and
\[
 mR^{O(1)}=o(q),\qquad q=o(D^{-\alpha}\precis),\qquad
 \precis R^{O(1)}=m^{1+o(1)} .
\]
A ratio is \emph{negligible} if it is $o(U^{-A})$ for every fixed $A>0$.
All asymptotic conditions are uniform within each level over the indicated
objects. We use Euclidean operator norms for complex matrices,
$\log^+x=\log\max(1,x)$, and normalized rank equal to rank divided by
state dimension. Array norms $\|\cdot\|_F,\|\cdot\|_1$ are the Euclidean
and sum norms of the full coordinate vector.

A chain has $\nu\ge1$ sites, $d_0\ge2$, $\nu+\log d_0\le U/2$, and slices
\begin{equation}\label{eq:chain}
 T(z)=B_{\rm out}B_{\nu,z_\nu}\cdots B_{1,z_1}B_{\rm in},
 \qquad z\in\{0,1\}^\nu .
\end{equation}
Each internal matrix acts on one state space. The two external indices
are $(y,i),(y',i')$ with $y,y'\in\{0,1\}^\nu$, $1\le i,i'\le d_0$.
Recall $\target(z)_{(y',i'),(y,i)}={\bf1}_{y'=z=y}{\bf1}_{i'=i}$.

\begin{definition}\label{def:comp}
A compressed model is a complex chain with state
$\C^{A_0}\otimes\C^{I_0}\otimes\C^{H_0}$, positive integral dimensions
satisfying
\begin{equation}\label{eq:discount}
 \log(A_0 I_0 H_0)\le \nu+\log d_0+U^{-\omega(1)},\qquad
 \frac{\nu-\log A_0-2\log H_0}{\log U}\longrightarrow\infty .
\end{equation}
Each internal matrix acts by
$e_a\otimes e_i\otimes v\mapsto e_a\otimes e_i\otimes B_{j,z_j}(a)v$
plus a correction of negligible normalized rank. End maps are arbitrary.
The model is \emph{bounded} if the log norms of end maps, main parts and
corrections are $m^{O(1)}$.
\end{definition}

The saving comes from the label $i$, which the main parts copy unchanged
without reading it. We must still pay for the choice $a$ and the moving
vector $v$.

\subsection{The external arithmetic obstruction}

Place the indices of a complex tensor at points of the Euclidean plane.
At each point, group just the indices located there. A restriction applies a linear map at
each point, allowing local contractions, permutations and scalar multiples.
A wire of size $s$ is $\sum_{i=1}^s e_i\otimes e_i$ and costs the distance
between its endpoints times $\log s$. Products of wires may use auxiliary
points and have additive cost. Write $\operatorname{TP}(T,a)$ if for
every $\epsilon>0$ and all sufficiently large integers $j$, the power
$T^{\otimes j}$ is a sum of at most $2^{\epsilon j}$ tensors, each an
exact restriction of a product of wires of cost at most $(a+\epsilon)j$.
The wires may differ between terms.

A target $Y$ is a finite product of wires and triples
$\sum_{i=1}^s e_i\otimes e_i\otimes e_i$, with local indices reordered
as desired. For a triple use the triangle's semiperimeter times $\log s$
as nominal cost. Add the nominal costs to obtain $w$.
The following statement is
\texttt{RobustPrice.obstruction} with \texttt{RobustPrice.assembled}
in \cite{Rob}. See \texttt{Tensor/Layout.lean}, \texttt{Tensor/Price.lean}
and \texttt{Tensor/Robust/Spec.lean} there. In these product layouts
the kernel of local linear maps is the product of their matrix entries,
as required by \texttt{Layout.Pure} and \texttt{Layout.Res}.

\Needspace{7\baselineskip}
\begin{theorem}[OpenAI {\cite{Rob}}]\label{th:rob}
Fix $Y,w$ as above, integers $u,v\ge0$ and real numbers $g>0$, $h\ge0$
with $uh<vg$. For all sufficiently large integers $r$ there are no
arrays $Z,A$ of the format of $Y^{\otimes r}$ such that
\begin{align*}
 &\operatorname{TP}(Z,(w-g)r),\qquad \operatorname{TP}(A,(w+h)r),\\
 &Z\in2^{-ur}\Z,\qquad A\in2^{vr}\Z\quad\text{entrywise},\qquad
 \|Y^{\otimes r}-Z-A\|_1\le2^{-r}.
\end{align*}
\end{theorem}

Let $\mathfrak p(T)$ be the infimum of admissible nonnegative $a$.
Any tensor with $M$ coordinates has price at most $\lambda\log M$ if
a tree of length $\lambda$ connects its output sites. Send one common
coordinate label along each edge, impose equality at branch points,
output the indicated local coordinates and insert its coefficient at
one site. The infimum is attained in the predicate by its $\epsilon$
slack. Local restriction cannot increase price, product prices are
subadditive, and $\mathfrak p(T^{\otimes s})=s\mathfrak p(T)$ for
positive integers $s$. For the reverse inequality group large powers into
blocks of $s$ and use the tree for the bounded remainder.

For tensors of one format and a connecting tree of length $\lambda>0$,
\begin{equation}\label{eq:price}
 \mathfrak p\Big(\sum_{i=1}^a T_i\Big)
 \le\lambda\log\Big(\sum_i2^{\mathfrak p(T_i)/\lambda}\Big)
 \le\max_i\mathfrak p(T_i)+\lambda\log a .
\end{equation}
Indeed group the $r$-fold expansion by multiplicities $r_i$. Supply one
order of each product at cost $\sum_i r_i\mathfrak p(T_i)+\epsilon r+
O_\epsilon(1)$ in at most $2^{\epsilon r}$ terms, treating small powers
exactly. A common tree label for one of $r!/\prod_i r_i!$ permutations
allows all output sites to permute slots and sum over the orders.
The multinomial theorem bounds the product of this number and
$\prod_i 2^{r_i\mathfrak p(T_i)/\lambda}$ by
$(\sum_i2^{\mathfrak p(T_i)/\lambda})^r$. There are at most $(r+1)^a$
multiplicity vectors for this fixed family. Letting the slack tend to
zero gives \eqref{eq:price}.
\subsection{Two paths for the state}

Put $\eta=U^{-20}$ and $\gamma=(\sqrt{1+4\eta^2}-1)/2\asymp U^{-40}$.
Use endpoints $x_0=(0,0)$, $x_{\nu+1}=(1,0)$ and bit sites
\[
 x_j=(a_j,2\eta a_j),\qquad a_j=\tfrac12-(\nu-j)U^{-3}/\nu
 \quad(1\le j\le\nu).
\]
Let $x'_j$ be their horizontal projections. Successive distances $\ell_j$
on the upper path and $b'_j$ on the lower satisfy
$\ell_j\ge U^{-4}$, $\sum b'_j=1$, $\sum\ell_j=1+2\gamma$.
The data index is a wire and each bit a triple on the two endpoints
and its site. The nominal cost of $\target$ is
\begin{equation}\label{eq:w}
 w_0=\log d_0+(1+\gamma)\nu+O(\gamma U^{-2}).
\end{equation}
Indeed the derivative of
$a\sqrt{1+4\eta^2}+\sqrt{(1-a)^2+4\eta^2 a^2}$
is $O(\eta^2)$ on the indicated interval of width $U^{-3}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\coordinate (l) at (0,0);
\coordinate (r) at (10,0);
\draw[thick,ink] (l)--(5,1.65)--(r);
\draw[very thick,pine] (l)--(r);
\foreach \x/\lab in {2.2/{1},3.6/{j},5/{\nu}}{
 \draw[gray,densely dashed] (\x,0)--(\x,{\x*1.65/5});
 \fill[ink] (\x,{\x*1.65/5}) circle (2pt) node[above=3pt] {$x_{\lab}$};
 \fill[pine] (\x,0) circle (2pt) node[below=3pt] {$x'_{\lab}$};}
\fill (l) circle(2pt) node[left] {$x_0$};
\fill (r) circle(2pt) node[right] {$x_{\nu+1}$};
\node[ink] at (8.6,1.33) {size $f$};
\node[pine] at (8.6,-.32) {size $c$};
\end{tikzpicture}
\caption{The shared index of size $c$ travels horizontally. Only the
size-$f$ index visits the bit sites. A correction can bring the shared
index to the upper path along the dashed segments. The last projected site $x'_\nu$ is the midpoint.
Vertical distances and the spread of bit sites are exaggerated.}\label{fig:path}
\end{figure}

\begin{lemma}\label{lem:price}
Every compressed model $T$ at a sufficiently large level satisfies
$\mathfrak p(T)\le w_0-\gamma/2$.
\end{lemma}
\begin{proof}
We begin with identical main blocks, then reduce to that case by polynomial interpolation.

\paragraph{A common block.}
First suppose the main parts are $I_c\otimes M_{j,z_j}$ with moving
dimension $f$, and
\[
 \log(cf)\le\nu+\log d_0+U^{-100},\qquad \nu-2\log f\ge1,\qquad
 \rk(\text{correction})\le cfU^{-500}.
\]
For step $j$ take the shared indices at $x'_{j-1},x'_j$ and the moving
indices at $x_{j-1},x_j$, with the bit output at $x_j$. Use an identity
step without a bit at $\nu+1$. The main part costs at most
$\beta_j=b'_j\log c+\ell_j\log f$ by \cref{fig:path}.
Stacking the two corrections at the output gives rank at most
$2cfU^{-500}$. For nonzero rank, factor through that dimension and
send the factored index along the upper segment, with two vertical
wires of size $c$. The price is at most
\[
 \ell_j\log(2cfU^{-500})+2\eta\log c
 \le\beta_j-350\ell_j\log U .
\]
Here $\ell_j-b'_j\le2\eta$, $\log c\le U$ and $4\eta U=o(\ell_j)$.
The upper and vertical segments connect these sites with length
$\lambda\le2\ell_j$. By \eqref{eq:price} the additional cost over
$\beta_j$ is at most $\lambda\log(1+U^{-175})\le\ell_j U^{-100}$.
Contract consecutive steps locally and apply the two end maps.
By \eqref{eq:w} the total is at most $\log(cf)+2\gamma\log f+O(U^{-100})\le w_0-\gamma/2$.

\paragraph{A block depending on a label.}
Set $s=\max(1,\lfloor\sqrt{A_0}/U^{300}\rfloor)$,
$b'=\lceil A_0/s\rceil$, $J_*=b'+\nu(s-1)$.
Encode each of the $A_0$ labels by a distinct pair
$0\le a<s$, $0\le b''<b'$. At time $j$ store $(a,y=b''+ja)$ with
$0\le y<J_*$. Pad maps and corrections by zero in these coordinates.
Now $c=sI_0$, $f=J_*H_0$. If $s=1$ then $sJ_*=A_0$.
Otherwise $1\le sJ_*/A_0\le1+(\nu+1)s^2/A_0=1+O(U^{-599})$.
In both cases $J_*=O(U^{300}\sqrt{A_0})$. Thus \eqref{eq:discount}
gives the stated dimension bounds, and padding preserves the rank bound.

Keep the padded end maps and corrections. In the main part preserve $a$
and the $I_0$ index. In block $y\to y'$ at step $j$ put the matrix
for the pair $(\delta,y-(j-1)\delta)$, $\delta=y'-y$ (zero for an
unassigned pair), multiplied by $X_0^{(\delta-a)^2}$.
At $X_0=0$ this is the original padded product. For $X_0\ne0$ the identity
\[
 (\delta-a)^2=\delta^2+(-2ay'+ja^2)-(-2ay+(j-1)a^2)
\]
gives diagonal basis changes at consecutive times removing all dependence
on $a$ from the main block. They change the end maps and preserve the
correction ranks. Hence the polynomial chain $T(X_0)$ has the required
price at every nonzero argument. If its degree is at most $B$, interpolate
$T(0)^{\otimes r}$ from $1+rB$ nonzero arguments. By \eqref{eq:price}
on a path of length less than two and the power rule, the price of
$T(0)$ is at most $w_0-\gamma/2+2\log(1+rB)/r$. Send $r$ to infinity
for this fixed chain.
\end{proof}

\subsection{Amplification after fixing the level}

\begin{proposition}\label{prop:finite}
Along a sequence as in \eqref{eq:scales} there can be no decompositions
\[
 Y=\target^{\otimes t}=A+Z+E_0,\quad A\in2^q\Z,\quad
 Z\in2^{-m}\Z\quad\text{entrywise},\qquad \|E_0\|_1\le 2^{-U^{350}},
\]
where $Z$ is a complex linear combination of at most $2^{O(U)}$ powers
$M^{\otimes t}$ of compressed models. No norm bounds on the models are
needed.
\end{proposition}
\begin{proof}
Write $w=tw_0$ and $G_0=t\gamma/10\asymp U^{60}$. By \cref{lem:price}
and \eqref{eq:price}, $\mathfrak p(Z)\le w-t\gamma/2+O(U)\le w-3G_0$.
The coordinate tree bound for any tensor in this format is
$B_0=2t(3\nu+2\log d_0)=O(U^{101})$, and $rB_0$ for any tensor in
the $r$-fold format. Set $\rho=U^{-200}$.

\emph{Fix one sufficiently large level.} For arbitrarily large $r$ expand
$Y^{\otimes r}$ using $Y=E_0+(Y-E_0)$ and discard the terms with at
least $\rho r$ copies of $E_0$. Since $\|Y-E_0\|_1\le2^{O(U^{101})}$,
their total norm is at most
\[
 2^r 2^{O(rU^{101})-\rho rU^{350}}\le2^{-r}.
\]
Only now expand $Y-E_0=Z+A$ in the remaining terms. Sum those with at
least $\rho r$ copies of $A$ into $A_r$ and the others into $Z_r$.
Since $E_0$ also has entries in $2^{-m}\Z$, we have entrywise
\[
 A_r\in 2^{vr}\Z,\qquad Z_r\in 2^{-ur}\Z,\qquad
 u=m,\quad v=\lfloor q\rho-m\rfloor .
\]
We have $\mathfrak p(A_r)\le rB_0$. In each term of $Z_r$ fewer than
$2\rho r$ factors are $A$ or $E_0$. There are at most $3^r$ terms, so
\[
 \mathfrak p(Z_r)\le r(w-3G_0+2\rho B_0+2\log 3)\le r(w-G_0).
\]
The ratio $q/m$ dominates every fixed power of $U$. Thus the level can
indeed be chosen with $v>0$ and $mB_0<vG_0$. Apply \cref{th:rob} to
the fixed product target $Y$ with $g=G_0$, $h=B_0$. This contradicts
the decompositions for arbitrarily large $r$. No uniformity of the
threshold in that theorem has been used.
\end{proof}

\section{Recovery from other places}\label{sec:trace}

Here we adapt the trace argument of \cite[\S6]{LGK} and
\cite[Proposition 3.3]{FW}. In the finite-place version each local
coefficient is lifted in its own congruence class. The bound at infinity
depends on the modulus of the class alone.

For a number field $K$ put $s=[K:\Q]$ and give a place $v$ weight $w_v$
equal to its local degree over the rational place divided by $s$. Use
ordinary moduli at infinity and $|\ell|_v=\ell^{-1}$ at $v\mid\ell$.
For an array $T$ define
\begin{equation}\label{eq:size}
 L_v(T)=\log^+\max_x|T_x|_v,\qquad
 \size(T)=\max_{v\mid\infty}L_v(T)+\sum_{v\nmid\infty} w_v L_v(T).
\end{equation}
Joint size means the size of a concatenation. Suprema at finite places
are taken before summation. For an ideal $I$ put
$\mathcal N(I)=(\mathrm NI)^{1/s}$. The denominator ideal
$\mathfrak a(T)=\{x\in\mathcal O_K:xT\text{ is integral}\}$ satisfies
$\log\mathcal N(\mathfrak a(T))=\sum_{v\nmid\infty}w_vL_v(T)$ by local
valuation. We use the following estimate, proved in \cref{app:approx}.

\begin{lemma}\label{lem:balls}
Prescribe closed balls in all $K_v$, of radii $\rho_v>0$ in the local
value groups at finite places, with almost all balls $\mathcal O_v$.
If $\prod_v\rho_v^{w_v}\ge s\rd(K)$, a single element of $K$ belongs
to all the balls. For finite conditions specifying a coset of a fractional
ideal $I$ the condition reads
$\prod_{v\mid\infty}\rho_v^{w_v}\ge s\rd(K)\mathcal N(I)$.
\end{lemma}

\begin{proposition}[Trace obstruction]\label{prop:trace}
Let $K$ vary with the levels of \eqref{eq:scales}, totally imaginary with
$s+\rd(K)\le m^{O(1)}$. Suppose an array $T$ over $K$ in the format
of \eqref{eq:chain} and an embedding $\sigma_0:K\hookrightarrow\C$ satisfy
\[
 \size(T)\le mR^{O(1)},\qquad
 \|\sigma_0T-\target\|_F\le2^{-U^{400}}\|\target\|_F .
\]
Neither of the following situations can occur along the sequence.
\begin{enumerate}
\item At complex places other than the distinguished place, of total
weight at least $D^{-\alpha}$, one embedding per place gives an array
within $2^{-\precis}$ in Frobenius norm of a bounded compressed model.
\item At places over a fixed prime $p$ of total weight at least
$D^{-\alpha}$, there are at each such $v$ at most $2^{O(U)}$ arrays
$T_{vj}$ over $K$ of the same format, and $c_{vj}\in K_v$ with
\begin{equation}\label{eq:interp}
 \max_x\left|\left(T^{\otimes t}-\sum_j c_{vj}T_{vj}^{\otimes t}\right)_x
 \right|_v\le 2^{-\precis}.
\end{equation}
They satisfy $\size(T_{vj})\le\precis R^{O(1)}$. For each fixed $C>0$
every sample at every complex embedding admits a bounded compressed model
with Frobenius error at most $2^{-\precis R^C}$. The samples and their
size bounds are fixed before $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $Y=\target^{\otimes t}$, $H_1=1+\max_\sigma\|\sigma T\|_F$ and
$\mathfrak a=\mathfrak a(T)$. The array has $2^{3\nu}d_0^2=2^{O(U)}$
coordinates. Thus
$t(\log H_1+\log\mathcal N(\mathfrak a))\le mR^{O(1)}=o(q)$.
At the distinguished embedding take the tensor power before taking the
real part. Multiplicativity of the Frobenius norm gives
\[
 \|\Re((\sigma_0T)^{\otimes t})-Y\|_F
 \le ((1+2^{-U^{400}})^t-1)\|Y\|_F\le2^{-U^{390}},
\]
since $\log\|Y\|_F=O(U^{101})$. In both cases the archimedean centers
for a trace multiplier $\xi$ will be $1/2$ at the distinguished pair of
embeddings and zero elsewhere.

\paragraph{Complex places.}
Take $\xi\in 2^q\mathfrak a^t$ with radii $2^{\precis/3}$ at the
selected places and $2^{-q}$ elsewhere at infinity.
The weighted log radius sum there is at least
$D^{-\alpha}\precis/3-q>q+t\log\mathcal N(\mathfrak a)+O(\log m)$
for any fixed implicit constant and large $m$. Thus \cref{lem:balls}
applies. Pair the models $M_\sigma$ by conjugation and put
\[
 A=\Tr_{K/\Q}(\xi T^{\otimes t}),\qquad
 Z'=-\sum_{\sigma\ {\rm selected}}\sigma(\xi)M_\sigma^{\otimes t},
\]
using both embeddings at each selected place. The trace is entrywise
in $2^q\Z$. The difference of $A+Z'$ from the desired real part has norm
at most
\[
 s(2^{-q}H_1^t+2^{-2\precis/3}tH_1^{t-1})\le 2^{-q/2}
\]
by telescoping and $\|M_\sigma\|_F\le H_1$.

\paragraph{Places above $p$.}
Take radius $2^{-q}$ at all archimedean places. At each selected finite
place multiply the localization of $2^q\mathfrak a^t$ by
$p^{-\lfloor\precis/(3\log p)\rfloor}$. The new ideal has log normalized
norm at most
\[
 q+t\log\mathcal N(\mathfrak a)-D^{-\alpha}(\precis/3-\log p).
\]
Again \cref{lem:balls} supplies $\xi$, with $|\xi|_v\le2^{\precis/3}$
at the selected places. For each $v,j$ let
$\mathfrak b_{vj}=2^q\mathfrak a(T_{vj})^t$.
Choose $\lambda_{vj}\in K$ in the coset
$\xi c_{vj}+\mathfrak b_{vj}\mathcal O_v$ at $v$ and in the localized
ideal at all other finite places. We can require
\[
 \max_\sigma|\sigma(\lambda_{vj})|
 \le s\rd(K)\mathcal N(\mathfrak b_{vj})\le 2^{\precis R^{O(1)}},
\]
even when the local center has a large denominator. Put
\[
 A=\Tr_{K/\Q}\left(\xi T^{\otimes t}
                    -\sum_{v,j}\lambda_{vj}T_{vj}^{\otimes t}\right).
\]
Away from the selected places the argument belongs to $2^q\mathcal O_v$.
At a selected place all other lifts vanish modulo that ideal, and its
own lifts can be replaced by the local centers. The remaining error has
modulus at most $2^{-2\precis/3}$ by \eqref{eq:interp}. This suffices
also for $p=2$, since $2\precis/3\ge q$. Thus $A$ is entrywise in $2^q\Z$.

Choose conjugate paired models and put
$Z'=\sum_{\sigma,v,j}\sigma(\lambda_{vj})M_{\sigma vj}^{\otimes t}$.
The Frobenius error from the replacements is at most
$2^{-\precis R^C+\precis R^{O(1)}}$. Indeed the norm of each model as
an array is bounded by one plus the sample norm. Telescoping loses at
most $t$ times the $(t-1)$st power of that bound per term, and there are
at most $s^2 2^{O(U)}$ terms. Thus the positive exponent is fixed before
choosing $C$. Make this error at most $2^{-q}$. The multiplier contributes
at most $s2^{-q}H_1^t$ more.

\paragraph{Recovering dyadic denominators.}
In both cases $\|Y-A-Z'\|_F\le2^{-U^{380}}$, where $Z'$ is a sum of
$2^{O(U)}$ or fewer scalar multiples of powers of bounded compressed models.
Factor each nonzero rank-$r$ correction through dimension $r$, using an
orthonormal image basis so that the other factor has no larger norm.
The end maps, the distinct main blocks, the two factors of each correction,
and the outer scalars give parameters with log norm $m^{O(1)}$.
Share them across repeated blocks and across copies. Each coordinate
is an integral polynomial of degree at most $a=1+t(2+2\nu)$ and
coefficient sum in absolute value at most $2^{U^{O(1)}}$, by expanding
paths with at most $2^{O(U)}$ states at each step.

Set $S_0=2^U$. Round real and imaginary parts to $S_0$ fractional bits,
pairing conjugate parameters. The integer parts also need at most $S_0$
bits since $m^{O(1)}=o(S_0)$. Telescoping monomials gives total sum-norm
error at most $2^{-S_0+m^{O(1)}}$, including $2^{O(U^{101})}$ coordinates.
Replace the base $2$ in all signed binary expansions by a common variable
$X_0$. This gives a Laurent polynomial
$\sum_{|j|\le aS_0}Z_j X_0^j$ with integral coefficients by conjugation.
Each parameter has coefficient sum at most $4S_0+2$, so
$\sum_j\|Z_j\|_1\le2^{U^{O(1)}}$.
Keep $Z=\sum_{j\ge-m} Z_j2^j$. The loss is at most
$2^{-m+U^{O(1)}}$, and changing the earlier Frobenius bound to sum norm
costs only $O(U^{101})$ bits. Hence $\|Y-A-Z\|_1\le2^{-U^{350}}$.

This last truncation and evaluation is a linear functional on the entire
Laurent polynomial space. Multiplying by $X_0^{aS_0}$ allows interpolation
at $2aS_0+1$ distinct nonzero complex arguments. Each substitution
preserves the repeated blocks, rank bounds and power structure.
Therefore $Z$ is still a combination of at most $2^{O(U)}$ permitted
powers, with entries in $2^{-m}\Z$. This contradicts \cref{prop:finite}.
\end{proof}

\section{Characters and mixed derivatives}\label{sec:coupling}

The next three sections implement the two sides of the trace obstruction.
At one embedding the chain should read bits. After relabeling, the same
chain should have repeated blocks whenever \eqref{eq:index} is large.
We develop both operations on the same state, following
\cite[\S\S7--9]{LGK} and \cite[Proposition 3.4]{FW}.
The first distinction is between finite Fourier labels, which can be
reduced modulo $N$, and the integral frequencies used in derivatives.

\subsection{The state and its bases}

Use \eqref{eq:scales} and set
\[
 J=\lceil mR^{40}\rceil,\quad J'=\lceil mR^{20}\rceil,\quad
 a=L^k,\quad T_\partial=J'+am .
\]
One jet is the space of functions on $V_\Z/NV_\Z$ with values in
$\C[\xi_1,\ldots,\xi_d]/(\xi)^J$. The original basis is the point
basis times the monomial basis. Write $\theta=\lambda/N$ for the finite
label divided by $N$, taken modulo $\Z^d$. For $M\in\GL_d(\C)$ use
the columns
\begin{equation}\label{eq:chi}
 \chi_r(\theta,\xi)=\exp\big(\tau r(\theta+M^{-1}\xi)\big)\bmod(\xi)^J,
 \quad r=q_0+Ni,\quad
 q_0\in[0,N)^d\cap\Z^d,\quad i\in\Z_{\ge0}^d,\quad |i|_1<J.
\end{equation}
Frequencies are rows. The exact shift by any integral row $v$ means
multiplication by $\chi_v$ defined by the same exponential.

Take $k$ groups of $L$ jets. A selection $c$ takes at most one jet from
each group, in group order. Put
$V_c=V_\Z^{\otimes |c|}$ and $r_c=\bigotimes_{j\in c}r_j$.
The empty selection uses $\Z$ and $1$. For each of the $a$ full
selections take an independent register $\C^S[u_c]/(u_c^m)$ with
$S\le\lat/N\lat$ of index $m$. On one such register write
\[
 [f]_h(\lambda,u)=\exp(\tau f(\lambda)/N)\exp(uf(h))\bmod u^m,
 \qquad f\in\lat^\vee,\quad h\in\lat_\C .
\]
We call $(S,h)$ \emph{conditioned} if the square matrix
\begin{equation}\label{eq:condition}
 \mathcal V(S,h)_{(\lambda,i),f}
 =\exp(\tau f(\lambda)/N)\frac{f(h)^i}{i!},
 \quad \lambda\in S,\quad 0\le i<m,\quad f\in[0,N)^b\cap\Z^b
\end{equation}
is invertible and both log norms are $O(m\log m)$. Its order is
$m|S|=N^b$. This is exactly the coefficient of $u^i$ in the displayed
column. The integer row in the cube is used to compute $f(h)$, even if
another lift of its residue would give the same finite character.

Each proper selection has a finite label $\lambda_c\in V_c/NV_c$ and
a vector $u_c$ of $d^{|c|}$ variables. Truncate the proper variables
\emph{jointly} to total degree $<J'$. The state is the tensor product
of jets and registers with this convention, using point and monomial
bases throughout. Its dimension is $\st=N^{ba}H_0$, where
\begin{equation}\label{eq:state}
 p_0=(1+dL)^k-(dL)^k,\qquad
 H_0=\left(N^d\binom{J-1+d}{d}\right)^{kL}
       N^{p_0}\binom{J'-1+p_0}{p_0}.
\end{equation}
Here $p_0=O(L^{k-1})$, so
$\log H_0=O(L^{k-1}\log m)$ and $\log\st=O(L^k\log m)=o(U)$.

\subsection{Two realizations of the coupling}

For two groups, the identity underlying the construction is
\[
 (r+v)\otimes(s+w)-(r+v)\otimes s-r\otimes(s+w)+r\otimes s
 =v\otimes w .
\]
Four evaluations with signs isolate a translation independent of the
starting frequencies. In the reverse direction, expanding around box
origins produces terms in just one of the two increments, and a constant.
The proper selections, including the empty one, store exactly these
lower-order terms. We now implement the identity for $k$ groups.

For $H\in\lat_\C$ let $\partial_c$ take one derivative on each chosen
jet, giving a covariant tensor, with $\partial_\varnothing$ the identity.
Differentiate the truncated representatives. Define
\[
 \mathscr D_H=\sum_{|c|<k}\partial_c(u_c)
             +\sum_{|c|=k} u_c\partial_c(H).
\]
Each summand raises register degree, so the exponential stops before
power $T_\partial$. The \emph{algebraic coupling} $\Theta_\pm(H)$ is
$\exp(\pm\mathscr D_H)$ times the commuting multiplier
\begin{equation}\label{eq:finitephase}
 \exp\left(\pm\frac{\tau}{N}\sum_c r_c(\lambda_c)\right)
\end{equation}
in the finite Fourier basis of the jets. This last operation uses
only residues, leaving all jet monomials unchanged.

In the $\chi_r$ bases the \emph{ideal coupling} $B_\pm(M,h)$ fixes the
jet frequencies and multiplies the registers by \eqref{eq:finitephase}
times
\begin{equation}\label{eq:ideal}
 \exp\left(\pm\sum_c r_c(\eta_c)\right),\qquad
 \eta_c=
 \begin{cases}
   (\tau M^{-1})^{\otimes|c|}u_c & |c|<k,\\
   u_c h & |c|=k .
 \end{cases}
\end{equation}
We usually take $h=(\tau M^{-1})^{\otimes k}H$, but
\eqref{eq:ideal} makes sense for any $h$.

\begin{lemma}\label{lem:couple}
Suppose $\|M\|+\|M^{-1}\|+\|H\|\le m^{O(1)}$ and
$h=(\tau M^{-1})^{\otimes k}H$.
\begin{enumerate}
\item The columns \eqref{eq:chi} are a basis, with both log norms
$O(J\log m)$ per jet. For $\|v\|_\infty\le m$, the exact shift takes
$r$ to $r+v$ inside its cube $Ni+[0,N)^d$ except on an $O(m/N)$
fraction of columns.
\item The difference $\Theta_\pm(H)-B_\pm(M,h)$ has normalized rank
at most $R^{-18}$. In the original and jet character bases the two
operators and the shifts with $\|v\|_\infty\le m$ have log norms at most $mR^{45}$.
For $\|h'-h\|\le1$ in either basis,
\[
 \|B_\pm(M,h')-B_\pm(M,h)\|\le 2^{mR^{45}}\|h'-h\|.
\]
\item In the original basis $\Theta_\pm(H)$ has entries in
$\Q(\zeta_N)[H]$ of degree $<T_\partial$, with
$\zeta_N=\exp(\tau/N)$ at the chosen embedding. For evaluations of
a fixed polynomial over a fixed number field at integer tuples of
polynomial size, the joint size and each finite $L_v$ are at most
$mR^{45}$ in any field containing the coefficients and $\mu_N$.
\item Let $K\supset\Q(\mu_N)$, $H\in\lat\otimes K$, and
$\sigma:K\hookrightarrow\C$. Under $\sigma(\zeta_N)=\exp(\tau\kappa/N)$ and a common jet
relabeling $\lambda\mapsto g\lambda$ for $g\in\GL_d(\Z/N)$, relabel
\[
 \lambda_c\longmapsto\kappa^{1-|c|}g^{\otimes |c|}\lambda_c.
\]
Then $\sigma\Theta_\pm(H)$ becomes $\Theta_\pm(\sigma H)$ on subgroup
$g^{\otimes k}S$, with all variables unchanged.
\end{enumerate}
\end{lemma}
\begin{proof}
After finite Fourier transformation fix $q_0$ and remove the common
factor $\exp(\tau q_0 M^{-1}\xi)$. Set $z=\tau NM^{-1}\xi$,
$Y_j=\exp(z_j)-1$. The remaining columns are
$\prod_j(1+Y_j)^{i_j}$. Binomial expansion and its inverse have column
sums at most $2^J$ in absolute value. The truncated exponential and
logarithm substitutions each cost at most $(C(1+\log J))^J$ in
coefficient sum on each monomial. Linear substitution in the truncated
ring, its inverse and the common factor cost $m^{O(J)}$. This proves
the basis bounds. The product identity for exponentials gives the shift
claim by counting boundary columns.

On untruncated exponentials the derivatives give $\tau r M^{-1}$,
hence the multiplier in \eqref{eq:ideal}. Truncating jets first can
only lose terms with at least one degree originally $\ge J$. At most
$T_\partial$ derivatives act on each jet. Thus the difference has image
in the sum of the top $T_\partial$ layers of individual jets. Their total
relative dimension is at most
\[
 kL\left(1-\prod_{i=0}^{d-1}(1-T_\partial/(J+i))\right)
 \le kLdT_\partial/J\le R^{-18}.
\]
In the original basis a derivative has norm at most $J$ and multiplication
by one variable has norm at most one. The finite multiplier is unitary.
In the character basis all $r$ have entries $O(NJ)$, so the exponents
in \eqref{eq:ideal} have polynomial operator bounds, also for their first
variation in $h$. Expanding powers below $T_\partial$ and telescoping
their differences costs $O(T_\partial\log m)$ bits. Shifts cost
$O(J\log m)$ by the truncated exponential. With all basis changes the
total is $O((T_\partial+kLJ)\log m)=o(mR^{45})$.

The finite Fourier maps and inverse cost a denominator $N^{dkL}$.
Derivatives have integer entries. If $b_1$ clears the fixed polynomial's
coefficients, $N^{dkL} b_1^{T_\partial} T_\partial!$ clears all the
entries simultaneously. Its logarithm and the bounds at every complex
embedding give (iii) by the product formula. Finally, each new Fourier
row is $\kappa r_j g^{-1}$ modulo $N$. Its tensor product on the new
$\lambda_c$ evaluates to $\kappa r_c(\lambda_c)$, including for the empty
selection. A unit scalar preserves a subgroup, and differentiation changes
only through $\sigma H$. This proves (iv).
\end{proof}

\section{A chain that reads the frequency digits}\label{sec:readout}

We build the array to which \cref{prop:trace} will be applied. Mixed
differences isolate a register, and a trigonometric polynomial tests
one bit of its Fourier label. All errors of small rank are corrected
before rounding. This last step allows the coefficients to be algebraic
without losing the rank estimates under conjugation.

\begin{proposition}\label{prop:readout}
Take a field $K$ as in \cref{prop:trace} containing $\mu_N$ and
$\sqrt{-1}$, a fixed $H_*\in\lat$, and a matrix $M$ with polynomially
bounded norm and inverse. Suppose $(S,(\tau M^{-1})^{\otimes k}H_*)$
is conditioned. For every integral row $r$ with $\|r\|_\infty\le m$ let $L_r$ be a
single-jet matrix over $K$ of size $mR^{O(1)}$ or less, differing from
the exact shift at $\sigma_0$ in the original basis by a matrix of norm
at most $2^{-mR^{100}}$ plus one of normalized rank $O(R^{-30})$.
Put
\[
 n_1=\lfloor\log(N/R^{20})\rfloor,\qquad
 \nu=ba n_1,\qquad d_0=H_0\lfloor N/2^{n_1}\rfloor^{ba}.
\]
There is a chain $T$ over $K$ on the state \eqref{eq:state} such that
\begin{align*}
 &\nu+\log d_0\le U/2,\qquad
 0\le\log\st-\nu-\log d_0=O(baR^{-20}),\\
 &\size(T)\le mR^{O(1)},\qquad
 \|\sigma_0T-\target\|_F\le2^{-U^{400}} .
\end{align*}
Each site matrix is a linear combination of at most $3R$ words in the
$\Theta_\pm(H_*)$ and single-jet $L_r$ of length at most
$k2^k(2k+1)$, plus a correction of normalized rank at most $R^{-1/4}$.
The empty word is allowed. The end maps, word coefficients and corrections
have Gaussian dyadic entries of joint size and individual finite-place log
bounds $mR^{O(1)}$. At places where the shifts have this local bound it
holds for the words, sites and array too.
\end{proposition}

\begin{proof}
We first describe the desired operators over the complex numbers.

\paragraph{Producing a translation.}
First use exact shifts and ideal couplings. Fix a full selection and
steps $v_1,\ldots,v_k$ in its jets. For each subset $I$ of those jets,
shift the jets in $I$, apply the coupling with sign $(-1)^{k-|I|}$,
and undo the shifts. Multiply the $2^k$ operations. Except on a fraction
$O_k(m/N)$ of columns, by \cref{lem:couple}, the effect is to replace
$r_i$ by $r_i+v_i$ inside the coupling for $i\in I$, returning each
frequency to its initial value. The alternating sum cancels every
selection missing any of the chosen jets. The one surviving term is
$v_1\otimes\cdots\otimes v_k$, both in the finite phase and in the
commuting truncated exponential. Thus up to that rank fraction we multiply
the chosen register by $[v_1\otimes\cdots\otimes v_k]_h$ alone, with
$h=(\tau M^{-1})^{\otimes k}H_*$.

For a standard basis covector $\omega$ of $\lat$ and $|u|<N$ use the
$k$ base-$m$ digits of $|u|$. For digit $j$ starting at zero take one
signed digit, $j$ copies of $m$ and $k-1-j$ copies of $1$ as multiples
of the factors of $\omega$. The resulting word realizes multiplication
by $[u\omega]_h$ within the asserted length and rank cost, since ranks of
product differences add as upper bounds. In the basis \eqref{eq:condition}
this is translation by $u\omega$ on the cube wherever the sum stays
inside it. At a further rank cost of $|u|/N$ we obtain cyclic translation.

\paragraph{Testing bits.}
Take the unitary Fourier transform of each full register in the
$[f]_h$ coordinates, with sign giving translation eigenvalue
$\exp(\tau u\theta_i)$ at grid positions
$\theta_i\in N^{-1}\Z\cap[0,1)$. There are $ba$ coordinates.
In each half-open interval of length $2^{-n_1}$ retain
$\lfloor N/2^{n_1}\rfloor$ grid points. Their first $n_1$ bits label
the interval, their ordinals within intervals and the factor $H_0$
give the data. The ideal end maps insert and extract these basis vectors.
Since $R^{20}\le N/2^{n_1}<2R^{20}$ we get the stated dimension bounds.
The full change on these registers costs $O(am\log m)=o(mR^2)$ bits
in both directions by conditioning.

On the circle convolve the indicators of $[0,1/2)$ and $[1/2,1)$
with $\cos^{2B}(\pi x)$ normalized to integral one, $B=\lfloor R/2\rfloor$.
Evaluate at $2^{j-1}\theta_i$ for bit $1\le j\le n_1$. The two functions
are nonnegative and sum to one. Each has at most $2B+1<3R$ terms,
coefficients of modulus at most one and frequencies
$|u|\le B2^{n_1-1}\le N/R^{19}$.
The unnormalized integral is $\gg R^{-1/2}$ by integrating near zero.
At distance at least $R^{-1/3}$ from an integer, the kernel before
normalization is at most $\exp(-cR^{1/3})$ by quadratic decay of cosine.
Thus the error beyond distance $R^{-1/3}$ from the jumps is at most
$\delta=2^{-c'R^{1/3}}$ for some $c'>0$. At closer points change the
tests to exact values. This diagonal change costs a rank fraction
$O(R^{-1/3}+2^{n_1}/N)$ by counting the preimages of the two intervals
on the grid, allowing one rounding error per component.

Use the corrected diagonal tests as ideal sites. For each retained input
the output label is unchanged and the word probabilities sum to one,
with the correct word of mass at least $1-\nu\delta$.
Thus the ideal array has sum-norm error
$2^\nu d_0\,2\nu\delta=o(2^{-U^{400}})$, including at dyadic endpoints.

\paragraph{Algebraic realization.}
In the original basis implement the Fourier terms by the words using
$L_r,\Theta_\pm(H_*)$, initially keeping the exact coefficients.
For comparison first remove the low-rank shift errors and replace the
couplings by ideal ones, at the corresponding rank cost. Tensoring
by identities preserves normalized rank. The remaining norm error is at
most
\[
 2^{-mR^{100}+O_k(mR^{45}+\log R)}
\]
per site by telescoping the short words with \cref{lem:couple}. No bound
on the removed terms enters this estimate. The total normalized rank
error, including the jump changes and both kinds of boundary, is
\[
 O_k\big(R(R^{-30}+R^{-18}+m/N+R^{-19})+R^{-1/3}+R^{-20}\big)
 \le R^{-1/4}.
\]
Subtract that low-rank difference. Its log norm is $mR^{O(1)}$ by
subtracting the ideal site and small error from the complete uncorrected
site.

Factor each correction through its rank as in \cref{prop:trace}. Round
both factors, the Fourier coefficients and the end maps in real and
imaginary parts to $\lceil mR^{C_2}\rceil$ fractional bits. Operator
norm conversion costs $O(U)$ bits. Taking a sufficiently large fixed
$C_2$ absorbs the log norms of the factors, words and summation costs,
so rounding changes each end or site by at most $2^{-mR^{100}}$.
The product of the rounded factors has the rank bound over $K$ and
at every embedding, with a common denominator $2^{2\lceil mR^{C_2}\rceil}$
for all rounded data. The actual sites and ends at $\sigma_0$ are now
within $2^{-mR^{100}/2}$ of the ideal ones. The ideal sites are contractions
in diagonal coordinates. Telescoping the chain in the original basis
and passing to Frobenius norm costs $O(UmR^2+U)$ bits, proving the claim.

Across all words and sites there are $O_k(UR)$ operator occurrences.
At finite places we may bound each path and then take the maximum by
ultrametricity, adding local log bounds over the occurrences. This
also controls the weighted sum. At complex embeddings entry-to-operator
conversion costs $O(U)$ bits per occurrence and summation costs
$O(\log R)$ per site. The common denominator bound and
\cref{lem:couple} give all the requested sizes.
\end{proof}

\section{Repeated blocks from a rational subspace}\label{sec:blocks}

We give the compression argument for both applications. It starts with
the chain format of \cref{prop:readout}, but the original full-register
columns may now be singular. We build a new basis on each coset, tile
its frequencies by boxes, and use the box number as the unread index
of \cref{def:comp}. Two kinds of boxes occur. Localization of the jet
frequencies is a hypothesis. The boxes for the full registers are
constructed in the proof.

\begin{definition}\label{def:local}
A family of single-jet operators is \emph{localized} for $M$ if for every
fixed $s>0$, each operator $A$ has a decomposition
\[
 A+\epsilon=B+F,\qquad \|\epsilon\|_{\rm original}\le2^{-\precis R^s},
 \qquad \rk F/\dim(\text{jet})=O(R^{-8}),
\]
where $B$ in the $\chi_r$ basis is block diagonal on boxes of integral
frequencies of diameter at most $\precis R^{O(1)}$ and log norm at most
$m^{O(1)}$. All occurrences on a given jet share a partition. Bounds on
the pieces may depend on $s$. The complete operators are fixed before $s$.
\end{definition}

\begin{proposition}\label{prop:blocks}
Take the state of \cref{sec:coupling} with any index-$m$ subgroup $S$,
and $\|M^{\pm1}\|+\|H\|\le m^{O(1)}$. Put
$h=(\tau M^{-1})^{\otimes k}H$. Suppose a nonzero rational $W$ satisfies
\begin{equation}\label{eq:smallW}
 \dist(h,W_\C)\le2^{-m^4},\qquad B(W)=D^{o(1)},\qquad
 d'=d_W(S)\ge D.
\end{equation}
Let a complex chain have the format \eqref{eq:chain}, with
\[
 0\le\log\st-\nu-\log d_0=U^{-\omega(1)},\qquad
 \log d_0=O(L^{k-1}\log m+a\log R).
\]
Each site matrix is a sum of at most $3R$ scalar multiples of words
of bounded length in $\Theta_\pm(H)$ and localized single-jet operators,
plus a correction of negligible normalized rank. Suppose end maps,
coefficients, corrections and complete single-jet matrices have original
log norms at most $\precis R^{O(1)}$ independently of $s$.
Then for each fixed $C>0$ the array admits a bounded compressed model
of Frobenius error at most $2^{-\precis R^C}$.
\end{proposition}

\begin{proof}
We first control perturbations in norm and then work entirely by rank and exact changes of coordinates.

\paragraph{All norm errors first.}
Choose $h'\in W_\C$ within $2^{-m^3}$ of $h$ as specified below.
Replace $A$ by $A+\epsilon$ and each coupling by
$\Theta_\pm(H)+B_\pm(M,h')-B_\pm(M,h)$.
The latter perturbation is at most $2^{-m^2}$ by \cref{lem:couple}.
The complete operators retain log bounds $\precis R^{O(1)}$ independent
of $s$. Telescoping in the original basis, including all sites, the
$O(R)$ terms per site and $2^{O(U)}$ array entries, gives Frobenius error
at most
\[
 (2^{-m^2}+2^{-\precis R^s})\,2^{\precis R^{O(1)}}.
\]
Since $\precis R^u=m^{1+o(1)}$ for every fixed $u$, choose $s$ sufficiently
large for the prescribed $C$. The rest of the proof represents this
perturbed chain exactly. At each change of main part we keep the
difference in the site correction.

Replace the perturbed single-jet factors in the main parts by $B$, and
the perturbed couplings by $B_\pm(M,h')$. These replacements cost
$O(R(R^{-8}+R^{-18}))$ in normalized rank per site. Only now do we use
the separate pieces in \cref{def:local}.

\paragraph{Recentering all jets at once.}
In the character basis fix a product of jet boxes. Write
$r_j=\rho_j+\Delta_j$, taking one integral origin $\rho_j$ in each box.
Then $\|\Delta_j\|_\infty\le\precis R^{O(1)}$. Both the single-jet main
parts and the ideal couplings preserve these products of boxes.
Use \eqref{eq:ideal} with $h'$. For every selection $q_*$ set
\[
 \lambda'_{q_*}=\sum_{c\supseteq q_*}
       \rho_{c\setminus q_*}\mathbin{\lrcorner}\lambda_c,\qquad
 \eta'_{q_*}=\sum_{c\supseteq q_*}
       \rho_{c\setminus q_*}\mathbin{\lrcorner}\eta_c ,
\]
contracting missing positions in group order. Keep full $\lambda_c,u_c$
unchanged, even if $h'=0$. For proper selections define $u'_{q_*}$ by
$\eta'_{q_*}=(\tau M^{-1})^{\otimes |q_*|}u'_{q_*}$.
The inverse uses $-\rho_j$, by the alternating sum over intermediate
subsets. Thus the finite labels are permuted, and the proper variables
undergo an affine substitution over the ring of truncated full variables.
It preserves the vector space of representatives of proper degree $<J'$.
Multilinearity gives
\[
 \sum_c r_c(\lambda_c)=\sum_{q_*}\Delta_{q_*}(\lambda'_{q_*})\pmod N,
 \qquad
 \sum_c r_c(\eta_c)=\sum_{q_*}\Delta_{q_*}(\eta'_{q_*}).
\]
The same change is used throughout this product of boxes, so it commutes
with the single-jet main parts.

This substitution need not preserve truncated multiplication. Let $\Pi$
truncate proper degree at $J'$ and $Q'$ express old variables in the new
ones. For multiplication $M_f$ the exact correction on representatives is
\[
 Q'\Pi M_f(Q')^{-1}
 =\Pi Q'M_f(Q')^{-1}-\Pi Q'(1-\Pi)M_f(Q')^{-1}.
\]
The second term has image in the top $am$ layers. Each reduction of
proper degree consumes at least as much full degree, which is bounded by
$a(m-1)$. This also justifies the calculation for formal exponentials by
finite truncation. The normalized rank is at most
$1-\prod_{i=0}^{p_0-1}(1-am/(J'+i))\le p_0am/J'\le R^{-18}$.
Both changes of basis have log norm $m^{O(1)}$ by expansion in degree
$<J'+am$ with polynomially bounded coefficients. Direct sums over boxes
average rank fractions. The new full-register multipliers are therefore
$[f]_{h'}$ with
\begin{equation}\label{eq:short}
 f=\pm\Delta_c,\qquad \|f\|_\infty\le(\precis R^{O(1)})^k
 \le ND^{2\alpha k+o(1)}.
\end{equation}
All remaining variable operations belong to the factor of dimension $H_0$.

\paragraph{A basis inside each coset.}
Take a basis attaining $B(W)$, write $w=\dim W$, and identify
$W_N=(\Z/N)^w$ by saturation. With $T_W=S\cap W_N$ one has
$d'=m|T_W|/N^w\le m$. On each coset $\lambda_0+T_W$ the register
dimension is $m|T_W|=d'N^w$. Set
\[
 Q_0=\lfloor D^{1/(2w)}\rfloor,\qquad B_0=Q_0N,\qquad
 J_0=\lceil d'/Q_0^w\rceil.
\]
Place $J_0$ disjoint integer boxes of side $B_0$ consecutively along the
first axis in $\Z^w$, starting at the origin. They consist of subcubes
of side $N$. Take the first $J_0-1$ boxes in full, and enough subcubes
of the last to make $d'$ subcubes in total. Frequencies $\beta$ so
obtained have polynomial size. Each subcube gives all characters of
$W_N$ once, hence each character of $T_W$ exactly $N^w/|T_W|$ times by
orthogonality. In the union each occurs $m$ times.

The orthogonal projection of $h$ to $W_\C$ has polynomially bounded
coordinates in this basis by a nonzero integral minor. Perturb each
coordinate independently and uniformly in the real interval
$[-2^{-2m^3},2^{-2m^3}]$. The resulting $h'$ obeys the required distance
bound. For distinct $\beta,\beta'$ condition on all but a coordinate with
nonzero integral difference. The probability that
$|(\beta-\beta')(h')|<2^{-m^4}$ is at most $2^{2m^3-m^4}$.
There are only polynomially many pairs. Fix a successful choice for all
cosets and jet boxes.

For $\lambda\in T_W$, after subtracting the coset representative, use
the columns
\[
 E_\beta(\lambda,u)=\exp(\tau\beta(\lambda)/N)
                    \exp(u\beta(h'))\bmod u^m .
\]
Fourier transformation on $T_W$ gives blocks of order $m$ with
Vandermonde nodes $\beta(h')$ and row divisors $i!$, up to normalization.
The numerator coefficient sum in Lagrange interpolation is bounded by
$(1+\max|\beta(h')|)^m$ and each denominator below in modulus by
$2^{-m^4(m-1)}$. Thus the basis and inverse have log norms $m^{O(1)}$.

\paragraph{Identical boxes.}
With $\bar f$ the restriction to the integral basis of $W$, multiplication
by $[f]_{h'}$ takes $E_\beta$ to
$\exp(\tau f(\lambda_0)/N)E_{\beta+\bar f}$, allowing the new subscript
in this formula to be outside the chosen set. By \eqref{eq:short},
$\|\bar f\|_\infty\le bB(W)\|f\|_\infty\le ND^{2\alpha k+o(1)}$.
Pad the last box in every full register, extending the actual sites and
end maps by zero. The dimension ratio is
\[
 (J_0Q_0^w/d')^a\le(1+D^{-1/2})^a .
\]
In the main parts replace translations by cyclic translations modulo
$B_0$ within each box, retaining the coset phase. At fixed jet frequencies
and coset, the boundary columns and the entire last box cost a fraction
at most
\[
 O_b(D^{2\alpha k+o(1)}/Q_0+Q_0^w/d')\le D^{-1/(3w)}
\]
since $2\alpha k=1/(50b)\le1/(50w)$. Add the costs over the $a$ full
registers. To see that padding is compatible with products, zero-extend
each factor first, inserting the old-space projection for an empty word.
Extending unchanged full coordinates by identities in the main parts
instead costs $O(aD^{-1/2})$ in normalized rank. Thus including earlier
changes, the added rank fraction per site is
\[
 O_{d,k}\big(R(R^{-8}+R^{-18}+aD^{-1/(3w)}+aD^{-1/2})\big),
\]
which is negligible.

Apply the same cyclic Fourier transform in every box. Its eigenvalues
depend on the within-box mode and the displacement, and the coset phase
is independent of the box number. The displacement can depend on the
jet frequencies in the $H_0$ factor. This gives \cref{def:comp} with
\[
 A_0=(|S/T_W|B_0^w)^a,\qquad I_0=J_0^a .
\]
The first index records cosets and modes, the second records boxes.
The log dimension increased negligibly. Also
$\log I_0\ge\tfrac12 a\log D$ whereas
$\log d_0+\log H_0=O(L^{k-1}\log m+a\log R)=o(a\log D)$.
Subtracting gives the second bound of \eqref{eq:discount}.

All basis changes and inverses cost $m^{O(1)}$ bits, including their
action on the two ends. Thus complete matrices retain polynomial log
bounds. The same holds for the main parts by localization, polynomial
coefficients in the proper-variable exponentials, and unitary cyclic
translations. Subtraction gives the bound for corrections as well.
\end{proof}

\section{Choosing the level and subgroup}\label{sec:selection}

The initial subgroup must work in two ways. The character matrix
\eqref{eq:condition} must be conditioned, and even after an arbitrary
linear relabeling modulo $N$ the index in \eqref{eq:index} must be large for every
subspace below the dimension threshold. We prove the selection result
in the form needed here, separating the prime choice of
\cite[Lemma 10.2]{LGK} from the averaging
in \cite[Propositions 6.3 and 16.3]{FW}.

\subsection{Separation before choosing complements}

Fix $h\ne0$ and a coordinate row $e_0$ with $e_0(h)\ne0$.
For a large real $M_0$, let $y\to\infty$, $y=o(\log M_0)$ and let
$\Lambda$ be the product of primes in $[y,2y]$.
We use the elementary estimate that $[x,2x]$ contains
$\gg x/\log x$ primes and $\log\Lambda\asymp y$. Indeed, for
$\vartheta(n)=\sum_{\ell\le n,\ \ell\ {\rm prime}}\log\ell$, divisibility
of $\binom n{\lfloor n/2\rfloor}$ by the primes above $\lceil n/2\rceil$
up to $n$, iterated by halving, gives $\vartheta(n)\le2n+O(\log(2n))$.
In $\log\binom{2n}n\ge2n-\log(2n+1)$ higher prime powers contribute
$O(\sqrt n\log n)$ by the factorial valuation formula, and first powers
in $(2n/3,n]$ contribute zero. Subtracting $\vartheta(2n/3)$ gives the
lower bound on $\vartheta(2n)-\vartheta(n)$, and taking $n=\lfloor x\rfloor$
suffices.

\begin{lemma}\label{lem:sep}
Let $W\subseteq\lat_\Q$ be rational of dimension $w\ge1$ and suppose
\begin{equation}\label{eq:sep}
 u\in\lat^\vee,\quad \|u\|_\infty<\Lambda,\quad u|_W\ne0
 \quad\Longrightarrow\quad |u(h)|\ge2^{-M_0^{1/10}} .
\end{equation}
There is a prime $q_*>2y$ such that $m=q_*\Lambda^w\in[M_0,2M_0]$,
$p\nmid m$, with the following property. Choose any complements
$C_\ell$ to $W_\ell$ modulo each $\ell\mid\Lambda$ and set
\[
 S=\{v\bmod N:v\bmod\ell\in C_\ell\ (\ell\mid\Lambda),\
                       e_0(v)=0\bmod q_*\}.
\]
Then $S$ has index $m$ and $(S,h)$ is conditioned uniformly in the
complements. For every automorphic image $S'$ and every rational $W'$
of dimension $r<w$, $\Lambda^{w-r}\mid d_{W'}(S')$.
\end{lemma}
\begin{proof}
There are $M_0^{1-o(1)}$ candidate primes in
$[M_0/\Lambda^w,2M_0/\Lambda^w]$, all larger than $2y$ and $p$
eventually. Also $y>p$. For each candidate, saturation and the Chinese
remainder theorem give index $m$. Fourier transformation on $S$ groups
\eqref{eq:condition} by restricted character, into blocks of $m$ columns
because the annihilator has order $m$. Up to $\sqrt{|S|}$ the blocks
are Vandermonde matrices on $f(h)$ with row divisors $i!$.

For distinct columns in a block, the difference divided by $N$ is
integral on lifts of $S$. These include $\Lambda$ times the coordinate
vectors off $e_0$ and $q_*\Lambda$ times its coordinate vector. Since
both rows lie in the prescribed cube,
\[
 f-f'=\frac N\Lambda\left(\frac j{q_*}e_0+u_0\right),\quad
 |j|<q_*\Lambda,\quad (u_0)_{e_0}=0,\quad \|u_0\|_\infty<\Lambda
\]
for integral $j,u_0$. For each $u_0$ at most one candidate prime permits
a nonintegral $j/q_*$ with
\[
 |j/q_*+u_0(h)/e_0(h)|<2^{-M_0^{1/5}},
\]
since two such fractions with different prime denominators are separated
by at least $(2M_0)^{-2}$. There are only $M_0^{o(1)}$ possible $u_0$.
Choose $q_*$ avoiding all these exceptions before choosing complements.

If the same inequality holds for an integral fraction, the row
$u=(j/q_*)e_0+u_0$ vanishes on $W$ by \eqref{eq:sep}. But $u/\Lambda$
is integral on the lifts of $S$, so $u$ annihilates $C_\ell$ as well as
$W_\ell$ modulo every $\ell\mid\Lambda$. Hence $\Lambda$ divides every
entry, impossible for a nonzero row of this length. Thus nodes are
separated by at least $(N/\Lambda)|e_0(h)|2^{-M_0^{1/5}}$.

For fixed $f,u_0$ the spacing as $j$ varies is at least
$N|e_0(h)|/(q_*\Lambda)\ge m^{k-1}|e_0(h)|$. Therefore at most
$M_0^{o(1)}$ other nodes lie within $m^{-3}$ of a given node.
The log reciprocal of each Lagrange denominator is bounded by
$3m\log m+M_0^{o(1)}(M_0^{1/5}+O_h(1))=O(m\log m)$.
Numerator coefficient sums are at most $(1+O_h(N))^{m-1}$.
Including the factorials and Fourier normalization proves conditioning.
Finally $S'$ retains codimension $w$ modulo each $\ell\mid\Lambda$.
Adding $W'_N$ fills at most $r$ dimensions. The quotient surjects onto
each residual quotient, so their coprime divisibilities multiply.
\end{proof}

\subsection{Stopping and averaging}

\begin{proposition}\label{prop:select}
Fix $2\le b_*\le b$. For each sufficiently large $m$ prime to $p$ let a
finite group $\Gamma_m$ act by automorphisms on $\lat/N\lat$.
Suppose the following hold.
\begin{enumerate}
\item For every nonzero rational $W$ with $\dim W<b_*$ and
$\dist(h,W_\C)<\eta$ for some fixed $\eta>0$, outside
$O(1+\log B(W))$ primes depending on $W$, whenever $\ell\mid N$
some element of $\Gamma_m$ moves $W_\ell$.
\item Along any sequence of levels \eqref{eq:scales} prime to $p$
with $(S,h)$ conditioned and $S$ of index $m$, take one nonzero rational
$W$ per level with $\log B(W)=o(\log D)$ and
$\dist(h,W_\C)\le2^{-m^4}$. For some fixed $C_0$ one eventually has
\begin{equation}\label{eq:conjugate}
 \frac{\#\{\gamma\in\Gamma_m\setminus\{1\}:d_W(\gamma S)\ge D\}}
 {|\Gamma_m|}\le C_0D^{-\alpha}.
\end{equation}
\end{enumerate}
Then in every sufficiently large window $[M_0,2M_0]$ one can choose
$m$ prime to $p$, an admissible $D$ as in \eqref{eq:scales}, and a
conditioned $(S,h)$ of index $m$ such that
\[
 d_{W'}(S')\ge D
 \quad\text{for every automorphic image $S'$ and rational }
 W'\text{ with }0<\dim W'<b_* .
\]
\end{proposition}

\begin{proof}
We find a space cut out by short rows, bound its dimension from below by averaging and then choose the final subgroup.

\paragraph{A subspace at a separated scale.}
Set $\delta=\alpha/100$, $\epsilon=(\delta/4)^b/200$ and, for
$0\le j\le b$, put
\[
 M_j=M_0^{100^{-j}},\qquad y_j=(\log M_0)^{\epsilon(4/\delta)^j},
 \qquad t_j=\lceil y_j^{\alpha/4}\rceil,\qquad D_j=y_j^{t_j}.
\]
Let $\Lambda_j$ be the prime product for $y_j$. Uniformly for
$m\in[M_j,2M_j]$ we have $y_j=o(\log M_j)$,
$\log R+y_j^\delta=o(\log D_j)$ and $\log D_j=o(y_j)$.
Start with $W_0=\lat_\Q$ and define $W_{j+1}$ by all integral rows
\[
 \|u\|_\infty\le2^{y_j^2},\qquad |u(h)|<2^{-M_j^{1/10}} .
\]
That is, intersect their kernels. The row sets increase and the spaces
decrease. For $1\le j\le b$ we have
\[
 \dist(h,(W_j)_\C)\le2^{-M_j^5},\qquad \log B(W_j)\le y_j^\delta.
\]
Indeed choose independent defining rows and a nonsingular square minor.
Correcting only those coordinates by the adjugate formula costs at most
$2^{O(y_{j-1}^2)-M_{j-1}^{1/10}}\le2^{-M_j^5}$, since
$M_{j-1}^{1/10}=M_j^{10}$. In particular $W_j\ne0$.
The same minor gives independent integral spanning columns of height
$H\le2^{O(y_{j-1}^2)}$. Project onto an invertible row submatrix of
these columns. The projected saturated lattice contains the projected
columns, so its index is at most the absolute determinant. A Hermite
basis has entries at most that index. Lifting by the inverse submatrix
gives a basis of height $H^{O_b(1)}$. Now $y_j^\delta=y_{j-1}^4$.
The bounds are immediate for the full space as well.

Some $j<b$ satisfies $W_j=W_{j+1}$, since $W_b\ne0$. At the first
such $j$, put $W=W_j$ and $w=\dim W$. Since $\Lambda_j<2^{y_j^2}$,
\eqref{eq:sep} holds for $M_j,y_j,W$. Choose $q_*$ and $m$ by
\cref{lem:sep}, leaving the complements free.

\paragraph{Averaging in the correct order.}
Suppose $w<b_*$ along an unbounded set of windows. Write
$Y=y_j$, $t'=t_j$, $D'=D_j$. We have
$\dist(h,W_\C)\le2^{-M_j^5}\le2^{-m^4}<\eta$ and
$\log B(W)\le Y^\delta=o(\log D')$.
Of the $r\gg Y/\log Y$ primes in $[Y,2Y]$, at most
$O(1+Y^\delta)=o(r)$ are exceptional. At each remaining prime a
uniform group element moves $W_\ell$ with probability at least $1/2$,
since the stabilizer is proper. By expectation a positive fraction
of elements move at least $r/4$ spaces. These elements are nonidentity.
This uses no independence among residual actions.

Fix one such $\gamma$ and choose complements independently and uniformly
over the primes. At a moved prime write $A=W_\ell$, $B=\gamma W_\ell$,
$I=A\cap B$. Projection onto $B$ along the uniform complement
$\gamma C_\ell$ induces a uniform linear map $A/I\to B/I$.
Indeed all projections are obtained from a fixed one by adding arbitrary
maps from the ambient quotient by $B$ to $B$. Restricting to $A/I$
and passing to $B/I$ is surjective on these spaces of maps, with equal
fibers. The induced square map of positive dimension is singular with
probability at least $1/\ell$, by exposing its last column. In that case
a vector in $A\setminus I$ projects into $I$. Subtracting its projection
gives a nonzero vector of $A\cap\gamma C_\ell$, so
$\ell\mid d_W(\gamma S)$.

Divide the moved primes as evenly as possible into $t'$ groups,
each of size $\gg Y/(t'\log Y)$. Independence of the complement choices
gives probability at least
\[
 (1-\exp(-c/(t'\log Y)))^{t'}
 \ge(c'/(t'\log Y))^{t'}\ge(D')^{-\alpha/2}
\]
of success in every group. The last inequality uses
$\log t'+\log\log Y+O(1)\le(\alpha/2)\log Y$. Success gives $t'$
distinct prime factors and $d_W(\gamma S)\ge D'$. Averaging now gives
a single choice of complements for which a fraction
$\gg(D')^{-\alpha/2}$ of all group elements are nonidentity successes.
The level, group and $W$ were fixed before this choice, and conditioning
holds for every choice. This contradicts \eqref{eq:conjugate} with
$D=D'$.

\paragraph{The original window.}
We have proved $w\ge b_*$ for all large windows. The space $W_1$
contains the stopping space, or equals $W_0$ if $j=0$. By its definition
it satisfies \eqref{eq:sep} at $M_0,y_0$. Reapply \cref{lem:sep} there.
The divisibility gives $d_{W'}(S')\ge\Lambda_0^{b_*-\dim W'}\ge D_0$.
Take $D=D_0$. No proximity or basis bound on $W'$ is needed.
\end{proof}

\section{A fixed chart for the complex and finite places}\label{sec:charts}

We now construct the shifts needed in \cref{prop:readout,prop:blocks}.
The constants for the rest of the proof may depend on the abelian
variety, the lift, the fields and bases fixed independently of $m$, and
the chosen prime. A \emph{receiving place} is any $v$ of $K_N$ above
the fixed $v_0$ of $F$. All estimates there are uniform in $v$ and $N$.
Throughout \cref{sec:charts,sec:approx,sec:heights,sec:transfer} take
$\sqrt{-1}\in F$ and $p\nmid m$. We first explain the local mechanism for an arbitrary fixed projective
chart. In \cref{sec:approx} we choose the chart so that it also supports
approximation of complex characters.

\subsection{Local coordinates and heights of rows}

Embed $B$ in projective space and let $\Delta$ be a proper hyperplane
section $X_0=0$. Put $U_B=B\setminus\Delta$. Fix affine generators
$\mathbf g$ of $E|_{U_B}$ including the base coordinates $X_i/X_0$.
Indeed a vector group torsor is trivial on an affine open by vanishing
of first cohomology of the corresponding quasi-coherent sheaf.
Use the proximity
\[
 \lambda_v(y)=\log\frac{\max_i|X_i(y)|_v}{|X_0(y)|_v},
\]
infinite on $\Delta$. For an array let $h_{\rm av}=\sum_v w_v L_v$,
distinguishing this average from \eqref{eq:size}.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:row}
For fixed $Q\in E(F)$, $[N]Y=[i]Q$, $0\le i<N$, the point
$y=\pi Y$ has projective height $O(1)$. Off $\Delta$ we have
\[
 L_v(i/N,\mathbf g(Y))\le C_v+
 C\big(\log^+|N|_v^{-1}+\lambda_v(y)\big),\qquad
 h_{\rm av}(i/N,\mathbf g(Y))=O(1+\log N).
\]
The constants $C_v$ come from the places of $F$ and vanish outside
a fixed finite set.
\end{lemma}
\begin{proof}
On the affine coordinate charts take regular sections $s_j$ of the
torsor. At a place $v$ always use a chart given by a maximal coordinate,
and write $Y=s_j(y)+u$. On the graph $z=x+y'$ the vector
$s_i(x)+s_j(y')-s_k(z)$ is regular in the three corresponding charts.
The graph is closed there, so its coordinates are polynomials in the
three sets of ratios. At maximal coordinates these errors are bounded
by $M_v\ge1$, equal to one almost everywhere. Include the vector
coordinates of $Q$ and the identity in this bound.
Adding $Y$ successively, the vector coordinate of $[N]Y$ differs from
$Nu$ by at most $M_v$ at finite places and $(N-1)M_v$ at infinity.
Computing $[i]Q$ in the same final chart bounds that coordinate by
$M_v$ or $(2i+1)M_v$, respectively. Hence $\|u\|_v\le M_v|N|_v^{-1}$
at finite places and $\|u\|_v\le3M_v$ at infinity, in maximum norm.
On the overlap with $U_B$ one needs only invert $X_0/X_j$ in addition
to using the bounded coordinates and $u$. This proves the local bound.

Let $\mathscr L=\mathcal O_B(1)$ and
$\mathscr H=\mathscr L\otimes[-1]^*\mathscr L$. For the symmetric
bundle $\mathscr H$ we have $[a]^*\mathscr H\simeq\mathscr H^{a^2}$
by the theorem of the cube \cite[Chapter I, Corollary 5.4]{AV}. By functoriality
of Weil heights \cite[Theorems 4.8 and 5.2]{Silv}, $h_{\mathscr H}=h_{\mathscr L}(y)+h_{\mathscr L}(-y)$
as a function of $y$ satisfies
$h_{\mathscr H}([2]y)=4h_{\mathscr H}(y)+O(1)$. Telescoping gives
$\widehat h(y)=\lim_j4^{-j}h_{\mathscr H}([2^j]y)
=h_{\mathscr H}(y)+O(1)$, and applying the pullback identity for each
fixed $a$ in this limit gives exact quadratic scaling. Therefore
\[
 0\le h_{\mathscr L}(y)\le h_{\mathscr H}(y)
 =(i/N)^2\widehat h(\pi Q)+O(1).
\]
The product formula gives $\sum_v w_v\lambda_v(y)=h_{\mathscr L}(y)$
off the hyperplane and $\sum_v w_v\log^+|N|_v^{-1}=\log N$.
\end{proof}

\subsection{Uniform translation discs}

We use Tate--Voloch separation in the following form
\cite[Main Theorem]{Scanlon}, \cite[Theorem 0.2 and \S1.1]{Corpet}.
For an abelian variety and a proper hyperplane section over a finite
extension of $\Q_p$, the proximity to the section of torsion points
over $\C_p$ outside its support is uniformly bounded. This also applies
to fixed powers of $B$. To see the projective normalization, take the
schematic closure of the variety in projective space over the valuation ring and the schematic closure of the section.
In a maximal-coordinate chart put $z=X_0/X_j$. Generators of the
closure ideal are multiples of $z$ on the generic fiber. After multiplying
by a fixed nonzero integral constant they are multiples of $z$ in the
chart. Thus $|z|_v\to0$ would force the integral-model distance to go
to zero. This argument uses only finitely many charts.

\begin{lemma}\label{lem:disc}
There are $\rho>0$ and $M_1\ge1$ such that for all $p\nmid N$ and
$T\in E[N]$ with $\pi T\notin\Delta$, the translate
$T+\exp_E u$ for $\|u\|_p\le\rho$ remains in the chart, with
\[
 \mathbf g(T+\exp_E u)
   =\sum_{\beta\ge0}\frac{u^\beta}{\beta!}(\partial^\beta\mathbf g)(T)
\]
of Gauss norm at most $M_1$. Here $\partial$ denotes the invariant
derivations in our Lie basis, and the Gauss norm is the supremum of
coefficient moduli weighted by $\rho^{|\beta|}$.
\end{lemma}
\begin{proof}
By \cref{lem:row} with $i=0$ and separation on $B$, the values at all
such $T$ are bounded, since $|N|_p=1$. Each derivation sends the generators
to fixed polynomials of degree at most $D_1$ with coefficient norms at
most $H_1\ge1$. After $j$ derivatives the degree is at most $1+jD_1$
and the coefficient norm at most $H_1^j$ by the ultrametric inequality.
Since $\operatorname{ord}_p(\beta!)\le|\beta|/(p-1)$, the Taylor
coefficients are bounded by $A^{|\beta|+1}$ for a fixed $A$, also at
$p=2$. Choose $\rho<A^{-1}$ so the exponential is a homomorphism on a
slightly larger disc in an identity chart.

The equality initially holds as a germ by invariant differentiation.
The convergent series satisfy all relations of the affine generators,
since substitution gives series with zero germ. They therefore give a
point $Z(u)$ of the chart on the entire disc. The graph of translation
by $T$ restricted to the identity chart times this chart is closed by
separatedness. Its equations vanish on $(\exp_E u,Z(u))$ as germs and
hence as power series. This proves the equality throughout the disc and
the asserted Gauss bound, also over complete extensions.
\end{proof}

For this chart choose $c>0$ once and for all so
$Q=[c]\widetilde P=\exp_E(c\zz)$ and $\|c\zz\|_p<\rho$.
This is possible by \cref{sec:rank} and further multiplication by powers
of $p$. For each $i$, \eqref{eq:gridmap} now puts all points with
$\pi T\notin\Delta$ in the chart. The fraction discarded in any of the
$n+1$ torsion slots is $O(N^{-2})$. In fact a fixed closed subset of
dimension $a'$ in an abelian variety meets a translate of its $N$-torsion
in $O(N^{2a'})$ points. On each component of dimension $b'$ intersect
with $b'$ general pullbacks under $[N]$ of hyperplanes through the
target point in a symmetric very ample embedding. The base locus is
finite, so each intersection can be made proper. The intersection number
is the component degree times $N^{2b'}$ by the same pullback formula.
This proves the count, including zero-dimensional components.

\section{Approximating and localizing complex characters}\label{sec:approx}

The two complex estimates have different purposes. At the distinguished
embedding we approximate a prescribed exponential to high order.
At the other embeddings we need only a short Fourier expansion away
from a small set. We give a finite-projection argument for the first
estimate, using Taylor series of holomorphic traces in place of the
section approximation in \cite[Lemma 19.4]{FW}. The localization argument
is adapted from \cite[Lemma 4.2]{FW}.

\subsection{Finite projection and holomorphic trace}

\begin{lemma}\label{lem:hol}
Let $h_0$ be a nonzero $F$-section of a very ample bundle on $B$,
with smooth Hermitian norm scaled to $\|h_0\|\le1$. Set $U_0=\{h_0\ne0\}$.
One can fix a nonzero $F$-section $h_B$ of a positive power, with
$U_B=\{h_B\ne0\}\subseteq U_0$, as follows. For any holomorphic function
$f$ on $U_0(\C)$ with $\log^+|f|\le Cm\|h_0\|^{-c}$, any
$0<\eta<1/4$ and any integer $l\ge1$, there is a polynomial $Q_l$
in fixed generators of $F[U_B]$, with complex coefficients, satisfying
\[
 \deg Q_l=O(l+1),\quad \log^+\|Q_l\|_{\rm coeff,1}=O(l+m\eta^{-c'}),
 \quad \sup_{\|h_B\|\ge\eta}|f-Q_l|\le 2^{-l+O(m\eta^{-c'})}.
\]
Here the coefficient norm is the sum of absolute values. The constants,
including $c'>0$, depend only on the fixed data and $C,c$.
In particular the chart is chosen independently of $f$.
\end{lemma}
\begin{proof}
Let $g_B=\dim B$. Choose $g_B$ more sections $h_1,\ldots,h_{g_B}$
over $F$ having no common zero with $h_0$ as a family, by avoiding the
components of each successive base locus. The resulting projection
to $\mathbb P^{g_B}$ is finite and onto. A positive-dimensional fiber
would contain a projective curve on which the very ample pullback of
$\mathcal O(1)$ has degree zero. Proper quasi-finiteness gives finiteness.
Thus $F[U_0]$ is finite over $F[t]$, $t_j=h_j/h_0$. Choose a function
field basis $b_1,\ldots,b_e$ among its module generators. Fixed powers
of $h_0$ clear their poles. The trace matrix
$G_{ij}(t)=\Tr(b_i b_j)$ has polynomial entries by integral closedness
and $D(t)=\det G(t)\ne0$ by separability. Take
$h_B=h_0^a D(t)$ with $a>\deg D$, scaling its metric to norm at most one.
On $\|h_B\|\ge\eta$ we have $\|h_0\|\gg\eta$ by divisibility,
$|D(t)|^{-1}\ll\eta^{-1}$ and $\|t\|_\infty\le K_0/\eta$ for fixed
$K_0\ge1$.

On the general unbranched locus write
$p_i(t)=\sum_{x\mapsto[1:t]} b_i(x)f(x)$.
These sums are single-valued holomorphic. Above the polydisc of radius
$r\ge1$, $\|h_0\|\gg(1+r)^{-1}$ since the maximum norm of the defining
sections is bounded below on the compact variety. Hence the sums are
bounded by $(1+r)^{O(1)}2^{O(m(1+r)^c)}$ up to a constant.
They extend holomorphically to the whole affine space. Indeed enclose
the exceptional set in a hypersurface and slice along a direction where
its equation is nonzero as a polynomial. On a small circle avoiding its
roots, also for nearby transverse parameters, the Cauchy integral gives
a joint extension by bounded removability on each slice.

On a general fiber the matrix $A=(b_i(x))_{x,i}$ satisfies $G=A^tA$,
$p=A^t(f(x))_x$. Thus, by continuation on $U_B$,
\[
 f(x)=D(t)^{-1}\sum_{i,j} b_i(x)(\operatorname{adj}G(t))_{ij}p_j(t).
\]
On the polydisc of radius $4K_0/\eta$, Cauchy's inequalities give
\[
 |[t^\beta]p_j|\le 2^{O(m\eta^{-c_1})}(\eta/(4K_0))^{|\beta|}.
\]
Truncating at total degree $l$ on radius $K_0/\eta$ costs at most
$2^{O(m\eta^{-c_1})}\sum_{a>l}\binom{a+g_B-1}{g_B-1}4^{-a}$,
which is $2^{-l+O(m\eta^{-c_1})}$. The reconstruction factors cost
at most a fixed power of $\eta^{-1}$. Express the regular functions
$b_i,t_j,D^{-1}$ in the given generators. Substitution increases degree
by at most a fixed factor and coefficient sum by $2^{O(l+1)}$, as desired.
\end{proof}

\subsection{Polar neighborhoods and algebraic jets}

Use this $h_B$ as the first projective coordinate in \cref{sec:charts},
completing to a very ample embedding. Choose generators containing
base generators and vector coordinates for a trivialization over $U_0$,
restricted to $U_B$, as well as the projective ratios. More precisely
the base generators are taken on $U_B$. This fixes the chart before
choosing $c$ and then $w$. In the distinguished model set
\[
 \phi(x,v,S)=(x,\exp_E(wx+\Omega v),\exp_{E^n}(\Omega S)).
\]
Use also the pure maps $\phi_\sigma$ with zero marking and periods
$\Omega_\sigma$ at every embedding of $F$. There are only finitely many
models. A row is a point $\theta\in[0,1)^d\cap N^{-1}\Z^d$.

For any fixed nonzero section on an abelian variety with a smooth
metric, its norm is Lipschitz in flat coordinates and
\begin{equation}\label{eq:tube}
 \operatorname{vol}\{\|h_B\|\le u\}=O(u^\epsilon),\qquad
 \Pr_{y\in y_0+B[N]}\{\|h_B(y)\|\le u\}=O((u+1/N)^\epsilon)
\end{equation}
for some $\epsilon>0$, uniformly in the translate. Near each zero choose
a direction of finite vanishing order. By Weierstrass preparation the
local function is a unit bounded away from zero times a monic polynomial
of some degree $a$ in that direction. Slices of the sublevel set are
covered by discs of radius $O(u^{1/a})$ around its roots. Integrate and
use compactness. Equal-volume torsion cells of diameter $O(1/N)$ prove
the second bound. The same reasoning applies to a norm defined using a
maximum of projective coordinates, locally comparable to a smooth metric.

Take $\eta=R^{-b_1}$ with fixed $b_1$ sufficiently large. In each model
let $X_{\rm bad}$ be the cube boundary together with points where any
base factor has section norm at most $8\eta$. For fixed first coordinate
every other slot projects to a full translate of the torsion grid, by
the period identification. By \eqref{eq:tube} and Lipschitz continuity
the $4\eta$ real sup-norm neighborhood of $X_{\rm bad}$ contains an
$O(R^{-40})$ fraction of rows. On the complex $c_0\eta$ neighborhood of
the good real part the section norms remain at least $4\eta$ for
sufficiently small fixed $c_0$. The generators there have modulus
$\eta^{-O(1)}$ up to a constant. Indeed the image of a fixed thickening
of the cube is compact, and powers of the fixed section clear the poles
on a finite affine covering.

A family of polynomials has \emph{coefficient bound} $B_f$ if a common
positive integer $\le2^{B_f}$ clears all denominators and all complex
conjugates of all coefficients have modulus at most $2^{B_f}$.
This controls every finite log norm and their weighted sum.

\begin{proposition}\label{prop:character}
Suppose $\sqrt{-1}\in F$. For all integral rows $r$ with $\|r\|_\infty\le m$ there
exist polynomials $f_r$ over $F$ in the scalar coordinate and the generators
on the $n+1$ copies of $E$, of degree and common coefficient bound
$mR^{O(1)}$. On every good row of the distinguished model, multiplication
by the jet of $f_r(\phi(\theta+M_*^{-1}\xi))$ differs from multiplication
by $\chi_r$ for $M_*$ by norm at most $2^{-mR^{100}}$.
All jet coefficients as polynomials in the center coordinates retain the
same type of degree and coefficient bounds.
\end{proposition}
\begin{proof}
Write $r=(r_0,r_1,\ldots,r_{n+1})$ in scalar and column slots and set
$\lambda_i=\tau r_i\Omega^{-1}$, $a_0=\tau r_0-\lambda_1 w$.
Then $\exp(\tau r\theta)$ factors into $\exp(a_0x)$ and the characters
$\chi_i^E(\exp_E z)=\exp(\lambda_i z)$ on these slots. These are
single-valued because $\lambda_i$ evaluates on periods in $\tau\Z$.
On the vector kernel their restrictions are exponentials of linear forms
$\beta_i$ of norm $O(m)$. Divide each by $\exp(\beta_i b)$ in the
vector coordinate $b$ over $U_0$. The quotient is constant on fibers
and holomorphic on $U_0$.

Its log modulus is bounded above by $Cm\|h_0\|^{-c_1}$ for fixed constants.
Indeed cover the base by compact subsets of algebraic trivializing opens.
Their sections have bounded local analytic logarithms on a finite refinement
by local invertibility. The vector coordinates of these sections on the
overlap with $U_0$ have poles cleared by a fixed power of $h_0$.
This proves the bound without choosing a global logarithm.

Apply \cref{lem:hol} to the base functions. Truncate $\exp(a_0x)$ and
the vector exponentials at the same degree $l$. Cauchy estimates in an
auxiliary scalar of radius two give tails at most
$2^{-l+O(m\eta^{-c_2})}$ on the complex good neighborhood. The base
functions and untruncated factors have log bounds $O(m\eta^{-c_2})$
after increasing $c_2$, so the product error has the same form.
Choose $l=\lceil mR^u\rceil$ with $u$ fixed so large that
\[
 m\eta^{-c_2}+mR^{100}+J\log(m/\eta)=o(l).
\]
The resulting polynomials have degree $O(l)$ and log coefficient sum
$O(l\log(2m))$. Round all coefficients in the chosen embedding to Gaussian
dyadics of denominator $2^{\lceil l(\log(2m))^2\rceil}$. The number of
monomials is $l^{O(1)}$, so the error is at most
$2^{-l(\log(2m))^2+O(l\log(2/\eta)+\log l)}$. The total is at most
$2^{-l/2}$. On a polydisc of radius $\gg\eta$ in $\xi$, Cauchy
estimates and conversion to multiplication norm cost
$O(J\log(2/\eta)+\log J)$ bits. This proves the approximation.

For the algebraic expression note that $M_*^{-1}\xi$ gives exactly the
scalar and invariant Lie increments $\xi$ in the target. Each derivation
on the generators increases degree by $O(1)$ and multiplies the coefficient
sum at each embedding by $O(1+\text{current degree})$.
If $b_2$ clears all generator derivative denominators, the extra denominator
$b_2^J J!$ suffices for all divided derivatives of total order $<J$.
The added cost $O(J\log(l+J+1))$ bits is admissible.
\end{proof}
\subsection{A common partition of the integer frequencies}

\begin{lemma}\label{lem:local}
Work in the labels of a target complex model, after any required
permutation. Suppose a family of operators has log norms
$\precis R^{O(1)}$ and differs by normalized rank $O(R^{-40})$
from pointwise multiplication on good rows by
\[
 G(\theta+M^{-1}\xi)\bmod(\xi)^J
\]
and zero on bad rows. Here $M^{\pm1}$ have polynomial norms and $G$
is holomorphic with $\log^+|G|\le H=\precis R^{O(1)}$ on the complex
good neighborhood described above. Then the operators are localized for
$M$ in the sense of \cref{def:local}, with rank loss $O(R^{-40})$.
The partition can use common numerical bounds for the whole family.
\end{lemma}
\begin{proof}
Write $D_0$ for the indicated pointwise operator. Its log norm is at most
$H+O(J\log m)$ by Cauchy on radius $\gg\eta/(1+\|M^{-1}\|)$.
For fixed $s>0$ choose $Q_1=\lceil\precis R^u\rceil$ so large that
$H+\precis R^s+(J+d)\log m=o(Q_1)$. Convolve the indicator inside the
cube of distance $>2\eta$ from $X_{\rm bad}$ with $Q_1$ smooth probability
kernels, each a fixed bump rescaled to sup radius $\eta/(2Q_1)$.
The cutoff $\psi$ is supported at distance at least $3\eta/2$ and is
one locally beyond distance $3\eta$ inside the cube. Assigning each
derivative to a different kernel gives derivative bounds
$(C Q_1/\eta)^j$ for order $j\le Q_1$. Extend $\psi G$ by zero and
periodize to $G_0$. By Leibniz and Cauchy its corresponding bounds are
$2^H(C'Q_1/\eta)^j$. Integrate by parts $Q_1$ times in a largest
frequency coordinate to obtain
\[
 |\widehat G_0(v)|\le2^H
 \left(\frac{C_2 Q_1}{\eta\|v\|_\infty}\right)^{Q_1},\qquad v\ne0.
\]
Keep frequencies through $T_0=\lceil C_3 Q_1/\eta\rceil$ in sup norm,
for sufficiently large fixed $C_3$. In the shell from $2^j T_0$ to
$2^{j+1}T_0$ there are $O((2^j T_0)^d)$ terms and each exponential has
jet coefficients bounded by
$(C_4(1+\|M^{-1}\|)2^j T_0)^J$. Thus each coefficient of the shell sum
has log modulus at most
\[
 H+O((J+d)\log m)+Q_1\log(C_2/C_3)-j(Q_1-J-d).
\]
The total tail is at most $2^{-2Q_1}$. These bounds justify termwise
differentiation through order $J-1$ and complex linear substitution.
On rows beyond $3\eta$ the real derivatives used here are those of the
holomorphic germ. Change $D_0$ there to truncated Fourier multiplication,
at original norm cost $\le2^{-\precis R^s}$ including the polynomial
number of jet monomials. Extending that multiplication to all rows
costs rank fraction $O(R^{-40})$. The extended operator has log norm
at most $H+O((J+d)\log m)$ by $|\widehat G_0|\le2^H$.

In each cube $Ni+[0,N)^d$ partition each coordinate into integral intervals
of lengths between $H_2=\lceil T_0 R^{42}\rceil$ and $3H_2$. This is
possible since $H_2=m^{1+o(1)}=o(N)$. A column farther than $T_0$ from
every face stays in its box for every retained frequency. Keeping just
the diagonal box blocks therefore costs rank fraction
$O_d((T_0+1)/H_2)$, with no factor for the number of shifts.
The block projection does not increase operator norm in the character
basis. The basis bounds of \cref{lem:couple} now give the assertion.
Arbitrary deleted rows were paid for by rank at the outset, so no
neighborhood of their permuted image is needed.
\end{proof}

We will use the lemma for $G$ equal to a polynomial of degree and
coefficient log bound $\precis R^{O(1)}$ composed with $\phi$ or
$\phi_\sigma$. The generator bounds above give the required log modulus,
since the number of variables is fixed. All real and complex neighborhoods
are formed in the target labels.

\section{Joint heights of operators on a grid}\label{sec:heights}

The estimate of \cref{lem:row} puts the maximum over entries of one
row inside the sum over places. We need to put the maximum over
\emph{all} rows there. The method of \cite[\S\S5 and 19]{FW} is to make
the large rows sparse at each place and then change the operators by
small rank. We give the details with a single eliminant on a power of
$B$ and a right factor common to all frequencies and coefficients.

\subsection{One partition at all places}

\begin{lemma}\label{lem:partition}
Fix $u\ge1$ and $A>0$. In $B[N]^u$ discard a fraction at most $R^{-A-2}$
and partition the rest into blocks of lengths between $R^{A+2}$ and
$R^{O(1)}$. This can be done with bounds $b_v\ge0$ on $K=K_N$ such that
\[
 \max_{v\mid\infty}b_v+\sum_{v\nmid\infty}w_v b_v\le R^{O(1)},
 \qquad \max_{v\mid v_0}b_v=O(1).
\]
For every block, every place and every translate $x\in B(\overline{K_v})^u$,
at most a fixed number $c_0$ of elements $T$ of the block violate
$\max_i\lambda_v(x_i+T_i)\le b_v$.
\end{lemma}
\begin{proof}
Let $r=\dim B+1$. The tuples $t\in B^r$ for which there is an $x\in B$
with all $x+t_j\in\Delta$ form a proper closed set. It is the proper
image of $B\times\Delta^r$ by $(x,z_j)\mapsto(z_j-x)_j$, of source
dimension $r\dim B-1$. Choose a positive-degree homogeneous form in the
Segre embedding over $F$ vanishing there but not identically on $B^r$.
Call the resulting multihomogeneous form $P_0$. Use $P_0$ together with
all monomials of its multidegree to re-embed $B^r$, and write $\mu_v$
for proximity to this first coordinate.

There are a fixed $e\ge1$ and fixed local constants $C_v$ from $F$,
zero almost everywhere, with
\begin{equation}\label{eq:elim}
 \min_j \lambda_v(x+t_j)\le C_v+e\mu_v(t)\qquad(P_0(t)\ne0).
\end{equation}
Indeed on the closed graph $z_j=x+t_j$ in maximal-coordinate charts
normalize each maximal coordinate to one. If $f_j$ is the first ratio
of $z_j$, the Nullstellensatz gives $P_0^e=\sum_j A_jf_j$ in the affine
graph ring. Ideal membership descends to $F$, and the finitely many
charts permit a common exponent. The $A_j$ are polynomials in bounded
coordinates, bounded by one almost everywhere. Here
$\mu_v=\log^+|P_0|_v^{-1}$ after normalization, proving \eqref{eq:elim}.
For a torsion tuple off this section, \cref{lem:row} on $B^r$ and
the product formula give $\sum_v w_v\mu_v(t)=O(1)$. Tate--Voloch
separation on $B^r$ gives $\mu_v(t)=O(1)$ at every receiving place.

Take $L_0=\lceil R^{2A+5}\rceil$ independent uniform elements of $B[N]^u$.
The probability of repetitions is $o(1)$. In each factor consider all
tuples from $r$ distinct indices in increasing order. At any one complex
embedding, \eqref{eq:tube} on $B^r$ bounds the probability of
$\mu_v(t)>\log N$ by $O(N^{-\epsilon})$ per tuple. In particular, at
one fixed embedding a union bound excludes $P_0(t)=0$ for any tuple
with failure probability $O(u L_0^r N^{-\epsilon})=o(1)$.

To control the maximum over all embeddings suppose $[K:\Q]\le N^{C_0}$
and choose a fixed integer $h$ with $h\epsilon>C_0+1$. For one factor
and embedding, the probability of $h$ pairwise disjoint $r$-tuples
all exceeding $\log N$ is $O_h(L_0^{rh}N^{-h\epsilon})$, since disjoint
tuples are independent. A union bound over at most $uN^{C_0}$ choices
still gives $o(1)$. Fix a sample avoiding all the indicated events.

At finite places take $b_v=C_v+e\max_t\mu_v(t)$ over the sampled tuples.
Summing the individual bounds gives a weighted finite sum
$O(1+uL_0^r)$ and the receiving bound is uniform. At infinity take
$b_v=C_v+e\log N$. By \eqref{eq:elim} there are at most $r-1$ exceptions
per factor at a finite place. At infinity $rh$ exceptions in one factor
would give $h$ disjoint offending tuples. Thus $c_0=urh$ suffices,
uniformly for translates of the sample and their subsets.
As long as the remaining density is at least $R^{-A-2}$, averaging
translations gives a translate containing at least $R^{-A-2}L_0$
remaining elements. Take them for the next block. Discard the final
remainder.
\end{proof}

\subsection{One right factor for all coefficients}

\begin{lemma}\label{lem:right}
On either grid $\grid_N(Q)$ or $\grid_N(0)$ give each row a space of
dimension $q_0$. Let $D_\nu$ be a finite family of rowwise block diagonal
matrices over $K$. Suppose their entries off the poles are polynomials in
\[
 i/N,\quad\mathbf g(Y),\quad\mathbf g(T_1),\ldots,\mathbf g(T_n)
\]
of degree at most $W R^{O(1)}$, $m\le W\le m^{O(1)}$. Assume the joint
size of the coefficients and their $L_v$ at each receiving place are
$\le W R^{O(1)}$. Set pole rows to zero, allowing any additional zeros.
For any fixed $A>0$ there is a single matrix $C$ over $K$ such that
\[
 \frac{\rk(I-C)}{\dim(\text{state on this grid})}=O(R^{-A}),\qquad
 \size(\mathcal X)+\max_{v\mid v_0} L_v(\mathcal X)\le W R^{O(1)},
 \qquad \mathcal X=(C,(D_\nu C)_\nu).
\]
The bounds are independent of the number of matrices and $q_0$.
\end{lemma}
\begin{proof}
For fixed $i$ the projected rows are a translate of $B[N]^{n+1}$.
Use \cref{lem:partition} for all $i$. Let $Z_j$ concatenate all entries
of row block $j$ over every $\nu$, let $H_v$ be the local coefficient
bound, and $D_1$ the degree bound. Off the poles, \cref{lem:row} gives
\[
 L_v(Z_j)\le H_v+{\bf1}_{v\mid\infty}O(\log(2+D_1))
 +D_1\left(C_v+C'\log^+|N|_v^{-1}
                      +C'\sum_y\lambda_v(y)\right)
\]
where $y$ runs over the base points in that row. The number of scalar
variables is fixed. Hence every row has $h_{\rm av}(Z_j)\le H=WR^{O(1)}$
including zero rows. Outside at most $c_0$ rows per block and place,
replace every proximity by $b_v$ to obtain a common bound $\beta_v$
with
\[
 \max_{v\mid\infty}\beta_v+\sum_{v\nmid\infty}w_v\beta_v+
 \max_{v\mid v_0}\beta_v\le WR^{O(1)}.
\]
Here $N$ is a unit at the receiving places.

Write $L_0\le R^{O(1)}$ for an integer upper bound on block length,
$d_*=[K:\Q]\rd(K)$ and $B_2=\lceil L_0 H+\log d_*\rceil$.
In a block of length $l$ put $U_{ih}=i^h$ for $1\le i\le l$,
$0\le h<c_0$. At each place let $I_v$ be the actual exceptional set
in the block. Let $V_v$ be the $c_0$ by $l$ matrix whose column $j$
for $j\in I_v$ is the coefficient vector of
\[
 \prod_{i\in I_v\setminus\{j\}}\frac{t-i}{j-i},
\]
and whose remaining columns are zero. Then $UV_v$ agrees with the
identity on exceptional rows. Its denominators divide $(L_0!)^{c_0}$
and the archimedean sizes of $U,V_v$ are at most $(2L_0)^{O_{c_0}(1)}$.

Put $M_v=2^{\max_j L_v(Z_j)}$ in this block. We have
$\sum_v w_v\log M_v\le lH$. By \cref{lem:balls} approximate the $V_v$
entrywise by one matrix $V'$ over $K$ with radii $M_v^{-1}$ at infinity
and $|2^{B_2}|_v^{-1}M_v^{-1}$ elsewhere. Indeed their weighted log sum
is at least $B_2-lH\ge\log d_*$. Use the factor
$C=(I_l-UV')\otimes I_{q_0}$ on the block. The rank cost is at most
$c_0q_0$. With $V_v$ in place of $V'$ the exceptional rows vanish in
$D_\nu C$. The change costs at most $|2^{B_2}|_v^{-1}$ in modulus at
finite places and $(2L_0)^{O_{c_0}(1)}$ at infinity, since the factor
$M_v$ cancels. The same bounds hold with identity row matrices, so
the whole array has local log bound
\[
 \beta_v+
 \begin{cases}
 O_{c_0}(\log(2L_0)) & v\mid\infty,\\
 {\bf1}_{v\mid2} B_2+c_0\log|L_0!|_v^{-1} & v\nmid\infty .
 \end{cases}
\]
These bounds are common to all blocks. Take their direct sum and put
zero on discarded rows. Block lengths are at least $R^{A+2}$, and the
discarded fraction is at most $R^{-A-2}$. Summing the finite bounds
by the product formula and using \cref{lem:field} proves the result,
including the bound at each receiving place when $p=2$.
\end{proof}

Thus even for a matrix polynomial $D(z)$ one pays the rank of $I-C$
only once in $D(z)(I-C)$. Further, any number of permutations of the
same arrays may be concatenated without increasing the local maxima.

\subsection{Lifting a low-rank constant}

\begin{lemma}\label{lem:liftmatrix}
Let $E_{v,j}$ be any finite family of local matrices at places $v\mid p$,
of rank at most $q_1\ge1$ and $L_v\le H'$. For $D_1\ge1$ there are
matrices $\widehat E_{v,j}$ over $K$ of no larger respective ranks within
$2^{-D_1}$ entrywise at their indicated places. Their concatenation $Y$
satisfies
\[
 \size(Y)+\max_{w\mid p}L_w(Y)
 \ll_p H'+D_1+\log(2+q_1)+\log([K:\Q]\rd(K)).
\]
\end{lemma}
\begin{proof}
For a nonzero matrix choose a minor of maximal modulus of order its
rank. Factor the matrix as $P'Q'$ using the corresponding columns as
$P'$. By Cramer's rule $Q'$ has entries of modulus at most one.
Set $e=\lceil H'/\log p\rceil$,
$u=e+\lceil(D_1+H'+2)/\log p\rceil$. For each factor entry $z$
approximate $p^e z$ at $v$ to $p^{-u}$, imposing integrality elsewhere
at finite places and modulus at most $[K:\Q]\rd(K)p^u$ at infinity.
The weighted product of radii in \cref{lem:balls} suffices. Divide back
by $p^e$ and multiply the factors. The errors on the factors are at most
$2^{-D_1-H'-2}$, giving the claim by ultrametricity. Zero matrices
stay zero. All products have common denominator $p^{2e}$ and archimedean
modulus at most $q_1([K:\Q]\rd(K)p^u)^2$. These bounds are independent
of the number of places or matrices.
\end{proof}

\section{Polynomial substitution on the original variety}\label{sec:transfer}

We can now state the analytic input to the two compression arguments.
We use the marked grid first and the pure torsion grid second. In the
second construction we truncate the Taylor expansion of the translate
of $f_r$ before extracting the jet. This keeps the two truncation orders additive. To avoid amplifying
the Taylor remainder, we lift a low-rank matrix evaluated at the true
logarithm separately.

\begin{proposition}\label{prop:shift}
Use the fixed chart of \cref{sec:approx}, the multiple $c$ of
\cref{sec:charts}, a fixed complex logarithm $w$ of $Q$ and
$K=K_N$ with $p\nmid m$. Identify rows by an extension of the distinguished
embedding of $F$. For integral rows $r$ with $\|r\|_\infty\le m$ there exist single-jet matrices
$L_r$ over $K$ with the following properties.
\begin{enumerate}
\item The matrices are fixed before $\precis$ and have joint size and
log bounds at each receiving place at most $mR^{O(1)}$.
At the distinguished embedding each differs from the shift for $M_*$
by norm at most $2^{-mR^{100}}$ plus normalized rank $O(R^{-40})$.
At every embedding extending the same embedding of $F$, after the
Galois relabeling of \eqref{eq:aff}, they are localized for $M_*$.
\item For $\precis$ as in \eqref{eq:scales} there are, at each
receiving $v$, matrix polynomials $L_{r,v}(z)$ in $n$ variables over
$K$ of degrees at most $\precis R^{O(1)}$ with
\begin{equation}\label{eq:true}
 \max_{\rm entries}|L_r-L_{r,v}(\zz)|_v\le2^{-30\precis}.
\end{equation}
Their coefficients jointly over $r,v$ have size and receiving log
bounds at most $\precis R^{O(1)}$. The samples at integral
$\|j\|_\infty\le m^2$ have joint size at most $\precis R^{O(1)}$.
At every complex embedding $\sigma$ they are localized for
\begin{equation}\label{eq:Mj}
 M_{\sigma,j}^{-1}(x,y,S)=
 (x,\Omega_\sigma^{-1}(y-cjx),\Omega_\sigma^{-1}S)
\end{equation}
after one linear relabeling depending on $v,\sigma$ and independent
of $r,j$.
\end{enumerate}
All complete matrices and their size bounds precede the choice of
localization accuracy in \cref{def:local}.
\end{proposition}

\subsection{The marked shifts}

Write $x=i/N$ and $\mathbf T=(T_1,\ldots,T_n)$.
In the single jet use variables $\xi=(\xi_0,\eta,\Xi)$, respectively
a scalar, a column and an $n$ by $n$ matrix. On $\grid_N(Q)$ let $A_r$
multiply on each row by
\begin{equation}\label{eq:marked}
 f_r(x+\xi_0,Y+\exp_E\eta,\mathbf T+\exp_{E^n}\Xi)\bmod(\xi)^J,
\end{equation}
setting pole rows to zero. Exponentials in jet formulas denote formal
expansions. The coefficients before evaluating the centers are algebraic
polynomials as in \cref{prop:character}. Apply \cref{lem:right} with
$W=m$, $A=40$ simultaneously to all $A_r$, obtaining $C_0$, and set
$L_r=A_r C_0$. This gives the size bounds in (i).
At the distinguished embedding, on good rows \eqref{eq:marked} is
precisely the multiplication of \cref{prop:character}, since the
increment $M_*^{-1}\xi$ gives the desired Lie increments. The good-row
difference extended by zero has norm at most $2^{-mR^{100}}$. The
remaining difference consists of bad rows and $A_r(C_0-I)$ and costs
$O(R^{-40})$ in normalized rank. Its log norm is bounded by subtraction
from the full operators.

At another extension of the distinguished embedding of $F$, the $f_r$
are unchanged. Relabeling by the Galois action puts the conjugate of
$A_r$ on the same marked complex grid. Good rows are taken in those
labels. The conjugate of $C_0-I$ has unchanged rank.
Since $\dim(\text{jet})=m^{O(1)}$, the complete operator log norms are
controlled by the joint size with an extra $O(\log m)$ bits. The
generator bounds in \cref{sec:approx} apply to $f_r\circ\phi$, so
\cref{lem:local} gives (i) for any later choice of $\precis$.

\subsection{Truncation at torsion points}

Let $\partial_1$ denote the $n$ invariant derivations in the first
$E$ slot, and use variables $x',V_1,V_*$ for the scalar, first and
remaining slots. Set $A_1=\lceil C_2\precis\rceil$ for a sufficiently
large fixed $C_2$ and form
\begin{equation}\label{eq:Phi}
 \Phi_{r,z}(x',V_1,V_*)=
 \sum_{|\beta|\le A_1}\frac{(cx'z)^\beta}{\beta!}
       (\partial_1^\beta f_r)(x',V_1,V_*).
\end{equation}
On a row $(i,T,\mathbf T)$ of $\grid_N(0)$ define two jets
\begin{align}
 D_{r,z}(\xi)&=\Phi_{r,z}(x+\xi_0,T+\exp_E(\eta-cz\xi_0),
                       \mathbf T+\exp_{E^n}\Xi)\bmod(\xi)^J,\label{eq:polyjet}\\
 D_{r,*}(\xi)&=f_r(x+\xi_0,T+\exp_E(cx\zz)+\exp_E\eta,
                       \mathbf T+\exp_{E^n}\Xi)\bmod(\xi)^J.\notag
\end{align}
Set both to zero when any of the torsion projections is on $\Delta$.
The second expression uses \eqref{eq:gridmap} at the specified $v$.

\begin{lemma}\label{lem:tail}
The polynomial \eqref{eq:Phi} and all coefficients of \eqref{eq:polyjet}
before center evaluation have degrees and common coefficient bound
$\precis R^{O(1)}$ in generators, scalar and $z$. At each receiving place,
entrywise for jet coefficients,
\[
 |D_{r,\zz}-D_{r,*}|_v\le 2^{-40\precis},\qquad
 \max(|D_{r,\zz}|_v,|D_{r,*}|_v)\le2^{O(B_f+J+1)},
\]
where $B_f=mR^{O(1)}$ bounds both the degrees and coefficients of the $f_r$.
\end{lemma}
\begin{proof}
Put $l=B_f+A_1+J+1$. The first truncation takes at most $A_1$
derivatives, then the jet takes at most $J$ more. First use independent
increments and then substitute $\eta-cz\xi_0$. This adds at most $J$
to the parameter degree and costs at most $(1+c)^J$ in coefficient sum.
As in \cref{prop:character}, a common extra denominator is
$b_2^{A_1+J}A_1!J!$, including scalar differentiation. Each derivative
costs a factor $O(l)$ in complex coefficient sum and adds bounded degree.
Thus degrees are $O(l)$ and the coefficient bound is $O(l\log(2+l))$.
Substituting $x=i/N$ would cost only another $O(l\log N)$ bits.

Choose fixed radii $\|c\zz\|_p<r_0<r_1<\rho$ and $0<\delta<1$ with
$\delta\max(1,\|c\zz\|_p)<r_1$. On $\|u\|_p\le r_1$, $\|\xi\|_p\le\delta$
consider
\[
 f_r\big(x+\xi_0,T+\exp_E(\eta-c\zz\xi_0+u),\mathbf T+\exp_{E^n}\Xi\big).
\]
Its Gauss norm is at most $2^{O(B_f+1)}$ by \cref{lem:disc}, the common
denominator and $|x|_v\le1$. Truncate in $u$ at degree $A_1$, then
substitute $u=c(x+\xi_0)\zz$. Invariant differentiation identifies the
result through jet degree $<J$ with $D_{r,\zz}$. Without truncation the
first increment becomes $\eta+cx\zz$, giving $D_{r,*}$.
The substituted $u$ has Gauss norm at most $r_0$. Hence each coefficient
of the error is bounded by
\[
 2^{O(B_f+1)}(r_0/r_1)^{A_1+1}\delta^{-J}\le2^{-40\precis},
\]
because $B_f+J=o(\precis)$ and we take $C_2\log(r_1/r_0)>41$.
Omitting the decay gives the individual bounds. Each entry of the
truncated multiplication matrix is zero or a single coefficient.
\end{proof}

\subsection{The correction at the true logarithm}

\begin{proof}[Completion of the proof of \cref{prop:shift}]
Let $D_r(z)$ be rowwise multiplication by \eqref{eq:polyjet} on the
pure grid. Apply \cref{lem:right} with $W=\precis$, $A=40$ once to all
coefficients of all $D_r(z)$, obtaining $C_1$. At each $v$ transport
the matrices to the marked order by \eqref{eq:gridmap}, denoting them
$D_{r,v}(z),C_{1,v}$. Permuting entries preserves the joint size and
receiving-place bounds for all $C_{1,v}$ and all coefficients of
$D_{r,v}(z)C_{1,v}$. Write $A_{r,v,*}$ for $A_r$ restricted to the
rows whose torsion projections in the pure order avoid $\Delta$, zero
elsewhere. Such rows remain in the chart after translation by
\cref{lem:disc}, so the restriction is multiplication by $D_{r,*}$.
The deleted fraction is $O((n+1)N^{-2})$. Thus
\[
 \frac{\rk(L_r-A_{r,v,*})}{\dim(\text{jet})}=O(R^{-40}),\qquad
 \max_{\rm entries}|A_{r,v,*}-D_{r,v}(\zz)|_v\le2^{-40\precis}.
\]

Following the constant correction in \cite[\S19.5, p.~91]{FW}, define
over $K_v$ the matrix
\begin{equation}\label{eq:correction}
 E_{r,v}=(L_r-A_{r,v,*})+D_{r,v}(\zz)(I-C_{1,v}).
\end{equation}
Its normalized rank is $O(R^{-40})$ by the two right-factor bounds.
For the local bound write the last term as
$D_{r,v}(\zz)-(D_{r,v}C_{1,v})(\zz)$. The first matrix is bounded
at this place by \cref{lem:tail}. For the second, evaluation at
the fixed $\zz$ adds at most the degree times $L_v(\zz)$ to the
corrected coefficient bound. Together with the bound on $L_r$ this
gives $L_v(E_{r,v})\le\precis R^{O(1)}$.
Apply \cref{lem:liftmatrix} to all these constants with accuracy
$2^{-40\precis}$. The resulting matrices $\widehat E_{r,v}$ over $K$
retain the rank bounds and joint estimates by \cref{lem:field}.
Now put
\[
 L_{r,v}(z)=D_{r,v}(z)C_{1,v}+\widehat E_{r,v}.
\]
The reason for evaluating the second summand of \eqref{eq:correction}
at $\zz$ is the exact cancellation
\begin{equation}\label{eq:cancel}
 L_r-L_{r,v}(\zz)=
 (A_{r,v,*}-D_{r,v}(\zz))+(E_{r,v}-\widehat E_{r,v}).
\end{equation}
No right factor multiplies the Taylor tail. Ultrametricity proves
\eqref{eq:true}, with room to spare. Integer evaluation does not increase
the finite coefficient maximum, and at infinity it costs at most degree
times $O(\log m)$ plus the logarithm of the monomial count.

Finally, pass from the marked order back to the pure grid at $v$ and
then to its complex labels at $\sigma$. By \eqref{eq:gridmap} this is a
single linear relabeling for every $r,j$. On the new good rows the
uncorrected sample acts by the jet of
\[
 (\sigma\Phi_{r,j})\big(\phi_\sigma(\theta+M_{\sigma,j}^{-1}\xi)\big).
\]
Indeed the first Lie increment is $\eta-cj\xi_0$, the other columns
give $\Xi$, and the scalar increment is $\xi_0$. Here $\Phi_{r,j}$ is
already a polynomial, so no complex convergence of a $p$-adic expansion
is required. The norms of $M_{\sigma,j}^{\pm1}$ are polynomial by
\eqref{eq:Mj}. Bad rows, the change by $C_{1,v}-I$, and the lifted
constant together cost normalized rank $O(R^{-40})$. Joint size bounds
the complete matrix, and \cref{lem:tail} and the generator bounds give
the log modulus bound in the good neighborhood. Apply \cref{lem:local}.
Only this last decomposition depends on its accuracy exponent.
\end{proof}

\section{The two applications of compression}\label{sec:synthesis}

We finish the proof of the exclusion. First we use only the marked
operators to verify the conjugation bound of \cref{prop:select}.
Only after selecting a level do we substitute the polynomial shifts.
This order avoids using the eventual index conclusion in its own proof.

\exclusion*

\begin{proof}
Suppose \eqref{eq:exclude} holds with $0<\dim\us<D_k$.
Enlarge $F$ to contain $\sqrt{-1}$, the fixed data of the chart, and
the extension in \cref{prop:test}, using the distinguished embedding
to identify the fields. The inclusion at all embeddings is unchanged
by restriction. Use the given $p$-adic embedding to define $v_0$.
By \cref{sec:rank}, $\zz\in F_{v_0}^n$, so $H(\zz)=e^{\otimes k}$
holds in every receiving completion. Fix $c,Q,w,M_*$ as in
\cref{prop:shift} and put
\[
 H_*=e^{\otimes k},\quad H_c=J_c^{\otimes k}H,\quad
 \us_c=J_c^{\otimes k}\us,\qquad J_c(x,v,S)=(x,cv,S).
\]
Then $H_c(\zz)=H_*$ and
$(D_\sigma K_{cj})^{\otimes k}(\sigma H_c)(j)\in(\us_c)_\C$
for all embeddings and integral $j$.
The distinguished vector is
\[
 h=(\tau M_*^{-1})^{\otimes k}H_*
   =(\tau,-\tau\Omega^{-1}w,\tau\Omega^{-1})^{\otimes k}.
\]
Its scalar component before powering is nonzero and its frame invertible.
For each $m$ prime to $p$, first fix an extension $\sigma_0$ to
$K_N$ of the distinguished embedding of $F$, choose $\zeta_N$ with
$\sigma_0(\zeta_N)=\exp(\tau/N)$ and use the resulting grid labels
of \cref{sec:grids}. In these labels $\Gamma_m=\Gal(K_N/F)$ acts by
$g_{\gamma,N}^{\otimes k}$ independently of the subgroup to be chosen.
Thus \cref{prop:move} gives \cref{prop:select}(i) with $b_*=D_k$.

\paragraph{The array before selection.}
Take any sequence in \cref{prop:select}(ii), with $S,W,D$ as there.
By \cref{lem:field} these totally imaginary fields meet the degree and
root discriminant bounds. The matrix in \cref{lem:sep} is precisely
\eqref{eq:condition}, including the same integral cube and row divisors.
Use \cref{prop:readout} for $M_*,H_*$ with the marked shifts of
\cref{prop:shift}(i). We obtain $T$ satisfying \cref{prop:trace}, since
$\|\target\|_F\ge1$. In both applications of \cref{prop:blocks} below,
\[
 \log\st-\nu-\log d_0=O(baR^{-20}),\qquad
 \log d_0=O(L^{k-1}\log m+a\log R)
\]
by \eqref{eq:state} and $N/2^{n_1}<2R^{20}$. The first bound and
$R^{-1/4}$ are negligible. The word lengths and counts have the required
bounds. Joint sizes control the original complex log norms at a cost of
$O(U)$ additional bits per matrix.

\paragraph{Conjugate embeddings.}
For each nonidentity $\gamma$ with $d_W(\gamma S)\ge D$, use the embedding
$\sigma_0\circ\gamma$. The marked shifts are localized for $M_*$ after
relabeling by $g_{\gamma,N}$. Apply the register permutation of
\cref{lem:couple}(iv), also acting on the input end map on the left
and the output end map by its inverse on the right. Internal permutations
cancel. The external array is exactly the conjugate of $T$, ranks are
unchanged, and the new subgroup is $\gamma S$ since the cyclotomic factor
is a unit. The parameter $H_*$ stays fixed. All conditions of
\cref{prop:blocks} hold by the assumptions on $W$, the rank bounds and
\cref{prop:shift}(i). We get a bounded compressed model within
$2^{-\precis}$, for example by taking $C=1$. Conditioning is used only
in the original construction.

The embeddings just used agree on $\sqrt{-1}$, so no two are conjugate
and none lies over the distinguished complex place of $K_N$ as an
absolute place. If their proportion in the group is $\lambda$, their
total weight is $2\lambda/[F:\Q]$. Thus violation of
\eqref{eq:conjugate} with $C_0=[F:\Q]$ along an unbounded subsequence
would contradict \cref{prop:trace}(i). This proves the second hypothesis
of \cref{prop:select}.

\paragraph{Selection and substitution.}
We now take the levels supplied by \cref{prop:select} and build $T$ again
as above. Every automorphic image $S'$ has $d_{\us_c}(S')\ge D$.
At each receiving place $v$ replace the letters
\[
 \Theta_\pm(H_*)\longmapsto\Theta_\pm(H_c(z)),\qquad
 L_r\longmapsto L_{r,v}(z).
\]
Keep all end maps, coefficients and site corrections. Denote the resulting
array by $T_v(z)$ and set $T_{vj}=T_v(j)$ for
$j\in\mathcal J=\{0,1,\ldots,m^2\}^n$.

Following \cite[proof of Proposition 3.6]{FW}, we check the powered
interpolation in \cref{prop:trace}(ii).
Each coordinate of $T_v(z)^{\otimes t}$ is a sum of path products with
$O_k(t(\nu+2))=O_k(U^{101})$ factors each. The degree per letter is
at most $\precis R^{O(1)}$ by \cref{lem:couple,prop:shift} and the fixed
degree of $H_c$. Thus total degree is $m^{1+o(1)}<m^2$.
At $\zz$ the couplings are exact and all letters, before and after
substitution, have $L_v\le mR^{O(1)}$ by \eqref{eq:true} and the
original local bounds. Each nonzero difference term contains an erroneous
shift. Ultrametricity avoids any cost for summing paths, so
\[
 \max_{\rm entries}|T^{\otimes t}-T_v(\zz)^{\otimes t}|_v
 \le 2^{-30\precis+O_k(U^{101})mR^{O(1)}}\le2^{-\precis}.
\]
Only after this comparison interpolate the powered polynomial, obtaining
\[
 T_v(\zz)^{\otimes t}=\sum_{j\in\mathcal J} c_{vj}T_{vj}^{\otimes t},
 \qquad
 c_{vj}=\prod_{i=1}^n\prod_{\substack{0\le a\le m^2\\a\ne j_i}}
                   \frac{\zz_i-a}{j_i-a}.
\]
All nodes are distinct in characteristic zero. The coefficients multiply exact samples. No mixed tensor products
occur, and the error from evaluating at the true logarithm is already
bounded before interpolation. There are $(m^2+1)^n\le2^{O(U)}$ samples.
The $O_k(UR)$ letter occurrences, including both symbols at every site,
cost $\precis R^{O(1)}$ in size by \cref{lem:couple,prop:readout,prop:shift}.
At finite places take maxima over paths. At infinity the number of paths
costs only $O_k(U^2+U\log R)$ bits. This fixes the samples and their
size bounds before any complex approximation.

\paragraph{Every complex embedding of every sample.}
For fixed $v,j,\sigma$ use the common relabeling $g$ of
\cref{prop:shift}(ii) and the accompanying register and endpoint
permutations. The subgroup becomes $S'=g^{\otimes k}S$ and the
coupling parameter becomes $(\sigma H_c)(j)$. The identity
$\tau M_{\sigma,j}^{-1}=D_\sigma K_{cj}$ shows that
\[
 h_{\sigma,j}=(\tau M_{\sigma,j}^{-1})^{\otimes k}(\sigma H_c)(j)
             \in(\us_c)_\C .
\]
Here the distance in \eqref{eq:smallW} is zero and the basis bound of
$\us_c$ is fixed. The selected index estimate applies independently of
$g$. Both matrix norms in \eqref{eq:Mj} and the parameter norm grow
polynomially. Thus \cref{prop:blocks} applies for every fixed $C>0$,
uniformly over these samples and embeddings. It allows even a zero
$h_{\sigma,j}$. By \cref{lem:field} the receiving places have a fixed
positive total weight, eventually at least $D^{-\alpha}$. We have proved
all conditions of \cref{prop:trace}(ii), a contradiction.
\end{proof}

This proves \cref{th:excl} and hence \cref{th:lift,th:ab,th:rank}.

\section{Concluding remarks}\label{sec:end}

The comparison of dimensions is qualitative. The degree $k$ is chosen
after taking a finite union of conjugate cones, and the large-power
threshold in the tensor obstruction is used only after fixing a level.
It would be useful to bound the $p$-adic absolute value of a nonzero
polynomial at the logarithm in terms of the degree and coefficient
height. Such a bound would require quantitative control beyond the
argument given here.

Simplicity matters for the comparison with the algebraic subgroup
bound. In Waldschmidt's example \cite[\S7.3]{W}, take three independent
rational points $P_1,P_2,P_3$ on an elliptic curve $E_0/\Q$. In $E_0^3$
take the subgroup generated by the columns of
\[
 \begin{pmatrix}
 0 & -P_3 & P_2\\ P_3 & 0 & -P_1\\ -P_2 & P_1 & 0
 \end{pmatrix}.
\]
The logarithm matrix is nonzero and alternating of order three, hence
has rank two, while Poonen's algebraic bound is three. See also
\cite[\S4.3]{Ganz} for the exterior-power interpretation. This illustrates
why the argument on rational directions in \cref{sec:rank} is needed.

Including height coordinates in the grid
would require new estimates on the corresponding extensions at arbitrary
reduction. The translation disc on a vector extension used here does
not supply those estimates.

\section*{Acknowledgments and use of AI}
The division-point method of Fan and Wan and the arithmetic tensor
methods of OpenAI are central to this work. AI systems were used
extensively in developing the arguments, checking individual deductions,
drafting the manuscript, and conducting separate section and manuscript
reviews. These checks do not constitute independent human peer review
or formal verification of this paper.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{alpha}
\bibliography{refs}

\begin{thebibliography}{{Ope}26d}

\bibitem[BC16]{BC}
Jean-Beno\^{i}t Bost and Fran{\c{c}}ois Charles.
\newblock Some remarks concerning the {Grothendieck} period conjecture.
\newblock {\em J. Reine Angew. Math.}, 714:175--208, 2016.
\newblock
  \href{https://www.math.ens.psl.eu/~charles/crelle-periods.pdf}{Advance online
  version, 2014},
  \href{https://doi.org/10.1515/crelle-2014-0025}{doi:10.1515/crelle-2014-0025}.

\bibitem[BQ21]{Lie}
Yves Benoist and Jean-Fran{\c{c}}ois Quint.
\newblock How far are {$p$}-adic {Lie} groups from algebraic groups?
\newblock \href{https://arxiv.org/abs/2101.10662v1}{arXiv:2101.10662v1}, 2021.

\bibitem[BSW26]{BSW}
Ashay Burungale, Christopher Skinner, and Xin Wan.
\newblock A refined non-vanishing of the {$p$}-adic logarithm of a rational
  point on an abelian variety.
\newblock \href{https://arxiv.org/abs/2603.20886v2}{arXiv:2603.20886v2}, 2026.

\bibitem[CM15]{CM}
Anna Cadoret and Ben Moonen.
\newblock Integral and adelic aspects of the {Mumford--Tate} conjecture.
\newblock \href{https://arxiv.org/abs/1508.06426v1}{arXiv:1508.06426v1}, 2015.

\bibitem[Cor13]{Corpet}
Cyrille Corpet.
\newblock Torsion subschemes and the {Tate--Voloch} conjecture over {$p$}-adic
  fields.
\newblock \href{https://arxiv.org/abs/1309.7237v1}{arXiv:1309.7237v1}, 2013.

\bibitem[Das23]{Dasgupta}
Samit Dasgupta.
\newblock Ranks of matrices of logarithms of algebraic numbers {I}: the
  theorems of {Baker} and {Waldschmidt--Masser}.
\newblock \href{https://arxiv.org/abs/2303.02037v1}{arXiv:2303.02037v1}, 2023.

\bibitem[Del82]{Del}
Pierre Deligne.
\newblock Hodge cycles on abelian varieties.
\newblock In {\em Hodge Cycles, Motives, and Shimura Varieties}, volume 900 of
  {\em Lecture Notes in Mathematics}, pages 9--100. Springer, 1982.
\newblock Notes by J. S. Milne. Numbering as in the
  \href{https://www.jmilne.org/math/Documents/Deligne82.pdf}{electronic
  revision, October 1, 2018}.

\bibitem[FP15]{FP}
Clemens Fuchs and Duc~Hiep Pham.
\newblock The {$p$}-adic analytic subgroup theorem revisited.
\newblock \href{https://arxiv.org/abs/1502.00768v1}{arXiv:1502.00768v1}, 2015.

\bibitem[FW26]{FW}
Yangyu Fan and Xin Wan.
\newblock Nondegeneracy of {Schneider}'s cyclotomic height at primes of good
  ordinary reduction.
\newblock \href{https://hexagonmath.org/pdf/2612.01654v1}{Hexagon
  2612.01654v1}, 2026.

\bibitem[Gan26]{Ganz}
David Ganz.
\newblock Computing bounds for {$p$}-adic closures of rational points.
\newblock \href{https://hexagonmath.org/pdf/2612.01545v1}{Hexagon
  2612.01545v1}, 2026.
\newblock AI-generated manuscript listing Ganz as contributor.

\bibitem[Gao16]{Gao}
Ziyang Gao.
\newblock Bi-algebraic system on the universal vectorial extension.
\newblock
  \href{https://ziyangjeremygao.github.io/articles/Oberwolfach2016.pdf}{Oberwolfach
  notes}, 2016.

\bibitem[Gro66]{Groth}
Alexander Grothendieck.
\newblock On the de {Rham} cohomology of algebraic varieties.
\newblock {\em
  \href{https://www.numdam.org/item/10.1007/BF02684807.pdf}{Publications
  Math\'ematiques de l'IH\'ES}}, 29:95--103, 1966.

\bibitem[HJ26]{HJ}
Kun He and Wenjie Jian.
\newblock Algebraic independence of semiabelian logarithms of dense cyclic
  generators and a five-dimensional counterexample.
\newblock
  \href{https://github.com/yyxxddjj/math-preprints/tree/9c76a0b2fdcb66749108d7c8f6fbbf3410c0e5a6/2026-12-semiabelian-logarithm-independence}{Preprint,
  v3, December 16}, 2026.

\bibitem[Mat10]{Matev}
Tzanko Matev.
\newblock The {$p$}-adic analytic subgroup theorem and applications.
\newblock \href{https://arxiv.org/abs/1010.3156v1}{arXiv:1010.3156v1}, 2010.

\bibitem[Mil07]{Milne}
James~S. Milne.
\newblock The fundamental theorem of complex multiplication.
\newblock \href{https://www.jmilne.org/math/articles/2007c.pdf}{Author's
  manuscript, May 23}, 2007.

\bibitem[Mil08]{AV}
James~S. Milne.
\newblock Abelian varieties.
\newblock \href{https://www.jmilne.org/math/CourseNotes/AV.pdf}{Course notes,
  version 2.0}, 2008.

\bibitem[{Ope}26a]{ATG}
{OpenAI}.
\newblock Arithmetic tensor geometry.
\newblock
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{Preprint
  dated December 9, revision \texttt{25d68c071b48}}, 2026.

\bibitem[{Ope}26b]{LGK}
{OpenAI}.
\newblock The conjectures of {Leopoldt} and {Gross--Kuz'min}.
\newblock
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-conjectures-of-Leopoldt-and-Gross-Kuzmin-December-11-2026/paper.pdf}{Preprint
  dated December 8, revision \texttt{25d68c071b48}}, 2026.

\bibitem[{Ope}26c]{MT}
{OpenAI}.
\newblock The {Mumford--Tate} conjecture for abelian varieties.
\newblock
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Mumford-Tate-conjecture-for-abelian-varieties-December-11-2026/build/main.tex}{Preprint
  dated December 9, revision \texttt{25d68c071b48}}, 2026.

\bibitem[{Ope}26d]{Rob}
{OpenAI}.
\newblock Robust label-price obstruction.
\newblock {Lean} sources in
  \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/Transcendence}{\texttt{openai/math}},
  revision \texttt{25d68c071b48}, 2026.
\newblock
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/Transcendence/Tensor/Robust/Spec.lean}{Obstruction
  statement} and
  \href{https://github.com/openai/math/blob/25d68c071b4859f800ddbe07a3d51f37830104d2/lean/OAI/NumberTheory/Transcendence/PadicLogarithms/Theorems.lean}{assembled
  theorem}.

\bibitem[Poo07]{Po}
Bjorn Poonen.
\newblock The {$p$}-adic closure of a subgroup of rational points on a
  commutative algebraic group.
\newblock \href{https://arxiv.org/abs/0711.5028v1}{arXiv:0711.5028v1}, 2007.

\bibitem[Poo17]{Poonen}
Bjorn Poonen.
\newblock {\em Rational Points on Varieties}.
\newblock American Mathematical Society, 2017.
\newblock \href{https://math.mit.edu/~poonen/papers/Qpoints.pdf}{Author's
  online edition}.

\bibitem[Pra25]{Prasad}
Dipendra Prasad.
\newblock Some questions in {Diophantine} approximation, real and {$p$}-adics.
\newblock \href{https://arxiv.org/abs/2505.15744v1}{arXiv:2505.15744v1}, 2025.

\bibitem[Sca99]{Scanlon}
Thomas Scanlon.
\newblock The conjecture of {Tate} and {Voloch} on {$p$}-adic proximity to
  torsion.
\newblock
  \href{https://math.berkeley.edu/~scanlon/papers/tvfo20m99.pdf}{Revised
  manuscript, March 20}, 1999.

\bibitem[Ser56]{Serre}
Jean-Pierre Serre.
\newblock G\'eom\'etrie alg\'ebrique et g\'eom\'etrie analytique.
\newblock {\em \href{https://www.numdam.org/item/10.5802/aif.59.pdf}{Annales de
  l'Institut Fourier}}, 6:1--42, 1956.

\bibitem[Sil24]{Silv}
Joseph~H. Silverman.
\newblock Canonical heights on abelian varieties.
\newblock
  \href{https://swc-math.github.io/aws/2024/2024SilvermanNotes.pdf}{Arizona
  Winter School lecture notes}, 2024.

\bibitem[Ste26]{St}
Stefan~Larus Stefansson.
\newblock Algebraic independence of {$p$}-adic elliptic logarithms and
  {Bernardi} heights.
\newblock \href{https://hexagonmath.org/pdf/2612.03870v1}{Hexagon
  2612.03870v1}, 2026.
\newblock AI-assisted preprint listing Stefansson as research coordinator.

\bibitem[Sut21]{Local}
Andrew~V. Sutherland.
\newblock The different and the discriminant.
\newblock
  \href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes12.pdf}{MIT
  18.785, Number Theory I, Lecture 12}, 2021.

\bibitem[{The}26]{Stacks}
{The Stacks Project Authors}.
\newblock Dimension of graded algebras over a field.
\newblock \href{https://stacks.math.columbia.edu/tag/00P6}{The Stacks Project,
  Tag 00P6}, 2026.
\newblock Accessed December 20, 2026.

\bibitem[Wal10]{W}
Michel Waldschmidt.
\newblock On the {$p$}-adic closure of a subgroup of rational points on an
  {Abelian} variety.
\newblock \href{https://arxiv.org/abs/1012.4823v1}{arXiv:1012.4823v1}, 2010.

\end{thebibliography}
\clearpage
\appendix
\section{Simultaneous approximation in a varying number field}\label{app:approx}

\begin{proof}[Proof of \cref{lem:balls}]
First, a full lattice $\Lambda\subset\R^s$ with dual minimum $\lambda$
has covering radius at most $s/\lambda$. To see this, periodize a Gaussian,
\[
 F_a(x)=\sum_{z\in\Lambda}e^{-\pi\|z-x\|^2/a^2}
 =\frac{a^s}{\operatorname{covol}\Lambda}
  \sum_{y\in\Lambda^*} e^{-\pi a^2\|y\|^2}e^{2\pi i\langle y,x\rangle}.
\]
The equality follows by integration of Fourier coefficients over a
fundamental domain and the Gaussian integral in each coordinate.
Both sums converge absolutely. Set $a=\sqrt s/\lambda$. Packing disjoint
balls of radius $\lambda/2$ around dual points shows that the shell
$[j\lambda,(j+1)\lambda)$ has at most $(2j+3)^s$ points. The nonconstant
part of the second sum at this or a larger $a$ has modulus at most
\[
 \sum_{j\ge1}(2j+3)^s e^{-\pi sj^2}
 \le\sum_{j\ge1}(5e^{-\pi})^{sj}<1/3.
\]
Distance at least $s/\lambda$ would give
$F_a(x)\le e^{-\pi s/2}F_{\sqrt2 a}(x)$ and hence
$2/3\le(4/3)(\sqrt2 e^{-\pi/2})^s$, impossible.

Clear denominators of the finite conditions and use the Chinese remainder
theorem to obtain a coset of an ideal, then divide back. The resulting
fractional ideal $I$ has $\mathcal N(I)=\prod_{v\nmid\infty}\rho_v^{-w_v}$.
Use the Minkowski embedding of $I$, multiplying complex coordinates by
$\sqrt2$, then divide each archimedean coordinate by $\rho_v$. In this
Euclidean lattice the dual consists of the conjugate embeddings of
$I^{-1}\mathfrak D^{-1}$ multiplied by the corresponding $\rho_v$,
where $\mathfrak D^{-1}$ is the trace dual of $\mathcal O_K$.
Indeed the inner product becomes the trace and $\Tr(zI)\subseteq\Z$
is equivalent to $zI\subseteq\mathfrak D^{-1}$.
The integral basis trace determinant gives
$\mathrm N\mathfrak D^{-1}=|\operatorname{disc} K|^{-1}$.
For nonzero $z$ in the dual ideal,
$|\mathrm N_{K/\Q}z|\ge(\mathrm NI\,|\operatorname{disc} K|)^{-1}$
by containment of the principal ideal. Arithmetic-geometric mean on
squared moduli, counting complex coordinates twice, now gives
\[
 \lambda\ge\sqrt{s}\,
 \frac{\prod_{v\mid\infty}\rho_v^{w_v}}{\mathcal N(I)\rd(K)}
 \ge s\sqrt s .
\]
The covering radius is at most one. Translating by the coset representative
and undoing the scaling gives every required archimedean bound.
\end{proof}

\end{document}